\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,indentfirst}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{unnumberedremark}{Remark}

\makeatletter
\let\OriginalContentsLine\addcontentsline
\let\OriginalBibliography\thebibliography
\let\OriginalAppendix\appendix
\let\OriginalLabel\label
\let\OriginalRef\ref
\let\OriginalCite\cite
\let\OriginalBibitem\bibitem
\newcommand{\PartLabel}[1]{\OriginalLabel{part\arabic{part}:#1}}
\NewDocumentCommand{\PartRef}{s m}{%
  \IfBooleanTF{#1}{\OriginalRef*{part\arabic{part}:#2}}{\OriginalRef{part\arabic{part}:#2}}}
\NewDocumentCommand{\PartCite}{o m}{%
  \let\PartKeys\@empty
  \@for\PartKey:=#2\do{%
    \ifx\PartKeys\@empty
      \edef\PartKeys{part\arabic{part}:\PartKey}%
    \else
      \edef\PartKeys{\PartKeys,part\arabic{part}:\PartKey}%
    \fi}%
  \IfNoValueTF{#1}
    {\edef\PartCitation{\noexpand\OriginalCite{\PartKeys}}}
    {\edef\PartCitation{\noexpand\OriginalCite[\unexpanded{#1}]{\PartKeys}}}%
  \PartCitation}
\NewDocumentCommand{\PartBibitem}{o m}{%
  \IfNoValueTF{#1}{\OriginalBibitem{part\arabic{part}:#2}}{\OriginalBibitem[#1]{part\arabic{part}:#2}}}
\newcommand{\StartPart}[1]{%
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{theorem}{0}%
  \renewcommand{\theHsection}{part\arabic{part}.\arabic{section}}%
  \section*{Contents}%
  \@starttoc{#1}%
  \renewcommand{\addcontentsline}[3]{%
    \def\ContentsExtension{##1}\def\MainContentsExtension{toc}%
    \ifx\ContentsExtension\MainContentsExtension
      \OriginalContentsLine{#1}{##2}{##3}%
    \else
      \OriginalContentsLine{##1}{##2}{##3}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \OriginalBibliography{##1}\addcontentsline{toc}{section}{\refname}}%
  \renewcommand{\appendix}{%
    \OriginalAppendix\renewcommand{\theHsection}{part\arabic{part}.appendix.\Alph{section}}}%
  \let\label\PartLabel
  \let\ltx@label\PartLabel
  \let\ref\PartRef
  \let\cite\PartCite
  \let\bibitem\PartBibitem}
\makeatother

\title{Counterexamples to four conjectures in the representation theory of algebras}
\author{Qiyue Tang}
\date{December 5, 2026}
\hypersetup{pdftitle={Counterexamples to four conjectures in the representation theory of algebras},pdfauthor={Qiyue Tang}}

\begin{document}
\maketitle
\begin{abstract}
We disprove Crawley--Boevey's generic dichotomy conjecture for Noetherian algebras (1992),
Ringel's matrix conjecture (2002), the general-field version of Ringel's
ten-simple-module bound for minimal wild algebras (2002), and
Schr\"oer's generic tameness conjecture with wildness defined over the
fixed ground field (2023).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 16G60. Secondary 16G20, 16D70, 13C05.
\par\textbf{Keywords.} Generic modules, endolength, minimal wild algebras,
matrix normal forms, representation embeddings.}
\endgroup
\tableofcontents

\clearpage
\part{Crawley--Boevey's generic dichotomy conjecture}
\begingroup
\StartPart{part1}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\m}{\mathfrak m}
\newcommand{\p}{\mathfrak p}
\newcommand{\Endol}{\operatorname{endol}}
\section{Introduction}\label{sec:intro}

Drozd's tame--wild theorem separates finite-dimensional algebras over
an algebraically closed field into two representation types
\cite{Drozd}. Crawley--Boevey related this distinction to
infinite-dimensional modules of finite length over their endomorphism
rings \cite{CB91}. Such modules provide a representation-theoretic
analogue of the function fields of one-parameter families.
For a tame finite-dimensional algebra over an algebraically closed
field $k$, the endomorphism ring of a generic module has nilpotent
radical and residue division ring $k(T)$, where $T$ is an indeterminate
\cite[Lemma~4.2 and p.~158]{CB92}.
The resulting formulation in terms of generic modules also makes sense
for rings that are not finite-dimensional over a field.

We use the conventions of \cite[\S7]{CB92}.
For a module $M$ over a ring $R$, its endomorphism ring acts on the
left by evaluation, and its \emph{endolength} is
\[
 \Endol_R(M)=\ell_{\End_R(M)}(M),
\]
where $\ell$ denotes composition length. A module of finite endolength
is \emph{endofinite}. A \emph{generic module} is an indecomposable
endofinite module of infinite composition length over $R$.
A \emph{Noetherian algebra} is a ring whose centre is Noetherian and
which is finitely generated as a module over its centre. In particular,
every commutative Noetherian ring is a Noetherian algebra.

A Noetherian algebra $R$ is \emph{generically tame} if, for every
positive integer $d$, there are only finitely many isomorphism classes
of generic $R$-modules of endolength $d$. It is \emph{generically wild}
if some generic $R$-module has an endomorphism ring that satisfies no
polynomial identity. Here PI refers to a polynomial identity, and the
endomorphism ring is the full ring of $R$-linear endomorphisms.
For the algebras and endomorphism rings over fields used below,
the identities can be taken to be nonzero polynomials in a free
associative algebra over the field.

Crawley--Boevey proved the generic tame--wild dichotomy for
finite-dimensional algebras over algebraically closed fields and
conjectured that the same alternative holds for Noetherian algebras
\cite[p.~159]{CB92}. With the preceding definitions, the conjecture
asserts that precisely one of generic tameness and generic wildness
holds. We give a counterexample in the commutative case.

\begin{theorem}\label{thm:main}
For every field $k$, there is a commutative Noetherian $k$-domain $R$
of Krull dimension one with the following properties.
\begin{enumerate}
\item There are infinitely many pairwise nonisomorphic generic
$R$-modules of endolength two.
\item If $G$ is any generic $R$-module and $d=\Endol_R(G)$, then
$\End_R(G)$ satisfies
\begin{equation}\label{eq:mainpi}
 [Z_1,Z_2][Z_3,Z_4]\cdots[Z_{2d-1},Z_{2d}]=0,
 \qquad [a,b]=ab-ba.
\end{equation}
Here $Z_1,\ldots,Z_{2d}$ are noncommuting indeterminates.
\end{enumerate}
Consequently, $R$ is neither generically tame nor generically wild.
\end{theorem}

The ring has countably many maximal ideals $\m_i$, indexed by $i\geq1$.
At each of them
the completed local ring is a split node,
\[
 \widehat{R_{\m_i}}\cong K_i[[u,v]]/(uv),
 \qquad K_i=R/\m_i.
\]
For every $d\geq1$,
\[
 R/\m_i^d\cong K_i[u,v]/(uv,u^d,v^d).
\]
For $d\geq2$ these finite-dimensional algebras are string algebras.
The maximal ideals provide distinct generic modules of endolength two.
Every indecomposable endofinite module of endolength $d$ factors
through $R_{\p}/\p^dR_{\p}$ for a unique prime $\p$.
These two facts account for the different behaviour of the two
generic conditions.

The ring construction is a nodal instance of Hochster's method
of prescribing infinitely many localizations
\cite[Proposition~1]{Hochster}.
It belongs to the study of non-open regular loci begun by Nagata
\cite{Nagata}. Klingler and Levy considered global Dedekind-like rings
with infinitely many maximal ideals whose completions are not discrete
valuation rings \cite[pp.~348--349]{KL1}, and described their global
representation theory in \cite{KL3}.
Heinzer and Levy subsequently constructed Dedekind-like domains with
arbitrarily many split singular maximal ideals
\cite[Theorems~2.1 and 4.4]{HL}. For an indeterminate $t$, their local
construction \cite[Lemma~2.2]{HL} specializes to ours through the identity
\[
 k[t(t-1),t^2(t-1)]=k+t(t-1)k[t].
\]
With $x=t(t-1)$, the relation $t^2=t+x$ implies that $k[t]$ is
generated over $k[x]$ by $1,t$. Multiplication by $x$ gives the identity.
Laszlo's exposition of Gabber's examples also contains an integral
one-dimensional scheme with infinitely many ordinary double points
\cite[Expos\'e~XIX, Remarque~2.3]{Gabber}.
We apply this ring-theoretic framework to generic modules: the fixed
endolength-two family and the control of every generic endomorphism
ring yield the failure of Crawley--Boevey's dichotomy.
All ring-theoretic properties needed for this application are proved
in Section~\ref{sec:ring}.

The module-theoretic input is the string and band description over an
arbitrary field. Ringel studied generic modules for string algebras and
their endomorphisms in \cite{Ringel}.
Crawley--Boevey's refined functors recover the scalar or band coefficient
attached to a word \cite[\S\S6--8]{CB18}.
Bennett-Tennenhaus and Crawley--Boevey subsequently classified all
indecomposable $\Sigma$-pure-injective modules for string algebras
\cite[Theorem~1.1]{BTCB}.
We state the needed consequences of these results and give the
endomorphism-ring argument in Section~\ref{sec:string}.
For algebraically independent elements $t_1,t_2,\ldots$ over $k$,
the construction in Section~\ref{sec:ring} uses
\[
 k[t_i(t_i-1),\,t_i^2(t_i-1)]
\]
for every field $k$. The resulting domain has fraction field
$k(t_1,t_2,\ldots)$, so it has infinite transcendence degree over $k$.

\section{Endofinite modules and central localization}\label{sec:endofinite}

All rings have an identity, and all modules are unital left modules.
For a ring $E$, write $J(E)$ for its Jacobson radical.
We use two standard facts about endofinite modules:
an endofinite module is $\Sigma$-pure-injective, and the endomorphism
ring of an indecomposable endofinite module is local
\cite[Theorem~3.1 and Propositions~4.1, 4.4]{CB92}.
A module is pure-injective if it is injective with respect to pure
exact sequences; an exact sequence is pure if it remains exact after
tensoring with every right module. The prefix $\Sigma$ means that
every direct sum of copies of the module is pure-injective.

\begin{lemma}\label{lem:radical}
Let $R$ be a ring and $M$ a nonzero endofinite $R$-module.
Put $E=\End_R(M)$ and let
$d=\ell_E(M)$. Then $J(E)^d=0$. If $M$ is indecomposable, every
noninvertible element of $E$ is nilpotent.
\end{lemma}
\begin{proof}
Choose an $E$-composition series
\[
 0=M_0\subset M_1\subset\cdots\subset M_d=M.
\]
The Jacobson radical annihilates each simple factor, so
$J(E)M_j\subset M_{j-1}$ for $1\leq j\leq d$. Iteration gives
$J(E)^dM=0$. The evaluation action of $E$ on $M$ is faithful:
an endomorphism acting as zero on every element of $M$ is the zero
endomorphism. Thus $J(E)^d=0$ as an ideal of $E$.
If $M$ is indecomposable, $E$ is local by the cited result, and its
nonunits are exactly $J(E)$. Their $d$th powers vanish.
\end{proof}

\begin{lemma}\label{lem:support}
Let $R$ be commutative and let $M$ be a nonzero indecomposable
endofinite $R$-module of endolength $d$. There is a unique prime
$\p$ of $R$ for which the given $R$-action extends to an action of
$R_{\p}/\p^dR_{\p}$. For this extension,
\begin{equation}\label{eq:endequality}
 \End_R(M)=\End_{R_{\p}/\p^dR_{\p}}(M).
\end{equation}
In particular, indecomposability and endolength are unchanged.
\end{lemma}
\begin{proof}
Put $E=\End_R(M)$ and $J=J(E)$. Commutativity of $R$ gives a
homomorphism $\rho:R\to Z(E)$ by scalar multiplication, where $Z(E)$
is the centre of $E$. The ring $E$ is local, so $E/J$ is a division
ring. Define
\[
 \p=\ker\bigl(R\xrightarrow{\rho}E\longrightarrow E/J\bigr).
\]
The image is a commutative subring of a division ring and hence is
an integral domain. Therefore $\p$ is prime.

For $s\notin\p$, $\rho(s)\notin J$ and $\rho(s)$ is invertible in $E$.
These inverses give the unique extension of the scalar action to
$R_{\p}$. Since $\rho(\p)\subset J$, Lemma~\ref{lem:radical} gives
$\p^dM=0$, and the localized action factors through the displayed
quotient.

If $f\in E$, then $f\rho(s)=\rho(s)f$ implies
$f\rho(s)^{-1}=\rho(s)^{-1}f$. Thus every $R$-endomorphism is linear
for the localized quotient. The reverse inclusion is immediate,
which proves \eqref{eq:endequality}. A direct-sum decomposition is
equivalent to a nontrivial idempotent in the endomorphism ring, so
indecomposability is preserved; the equality also preserves endolength.

For uniqueness, suppose that the same $R$-action factors through
$R_{\mathfrak q}/\mathfrak q^dR_{\mathfrak q}$ for another prime
$\mathfrak q$. Elements outside $\mathfrak q$ act invertibly, while
elements of $\mathfrak q$ act nilpotently. On the nonzero module $M$
these two possibilities are disjoint. By our construction they
characterize the complement of $\p$ and $\p$, respectively.
Consequently $\mathfrak q=\p$.
\end{proof}

\section{Endomorphism rings for string algebras}\label{sec:string}

A finite-dimensional \emph{string algebra}
over a field $K$ is an algebra $B=KQ/I$, where $KQ$ is the path
algebra of a finite quiver $Q$, $I$ is an admissible ideal generated
by paths, at most two arrows start at each vertex and at most two
end there, and each arrow has at most one allowed
successor and at most one allowed predecessor. Here a path is
allowed if it is not in $I$; admissibility means that for some
$n\geq2$, the ideal generated by all paths of length $n$ is contained
in $I$, and $I$ is contained in the ideal generated by paths of
length two.

A word uses arrows and formal inverse arrows, with consecutive
endpoints matched, without adjacent cancellation and without a
relation or its inverse occurring as a subword. Words may be finite,
one-sided infinite, or two-sided infinite. A nonperiodic word $w$
defines a string module $M(w)$: it has one basis vector at each
position of the word, the arrow maps between adjacent positions are
the identity in the direction prescribed by the letter, and all
other arrow maps are zero.

For a two-sided periodic word $w$ of least period $n$, the same
construction has a commuting right action of
\[
 L=K[T,T^{-1}]
\]
by translation through one period. The resulting $B$--$L$-bimodule,
also denoted $M(w)$, is free of rank $n$ over $L$. For an $L$-module
$V$ set
\[
 M(w,V)=M(w)\otimes_L V.
\]
Its underlying $K$-vector space is a direct sum of $n$ coefficient
copies $V_0,\ldots,V_{n-1}$ of $V$. This construction is a
$K$-linear functor in $V$.

Fix an orientation and an index-zero position for each word when
choosing its matching refined functor. We use the following
published results.
\begin{enumerate}
\item Every indecomposable $\Sigma$-pure-injective $B$-module is a
string module $M(w)$ or a band module $M(w,V)$, with $V$
indecomposable and $\Sigma$-pure-injective over $L$
\cite[Theorem~1.1 and the following paragraph]{BTCB}.
The possible $V$ are finite-dimensional indecomposables, Pr\"ufer
modules, and $K(T)$.
\item For a nonperiodic word $w$, a matching refined functor
$F_w$ is defined on all $B$-modules, is $K$-linear, and satisfies
$F_w(M(w))\cong K$
\cite[\S7 and Lemma~8.2]{CB18}.
\item For a periodic word $w$, a matching refined functor $F_w$
takes values in $L$-modules and satisfies
$F_w(M(w,V))\cong V$
\cite[\S7 and Lemma~8.5]{CB18}.
This identification is natural for homomorphisms induced from the
coefficient module $V$.
\end{enumerate}

The last naturality statement follows from the
quotient description in \cite[Lemma~8.5(i)]{CB18}.
The refined functor is a quotient $F_w^+/F_w^-$ of functorial
subspaces. On $M(w,V)$ its numerator is the direct sum of its
denominator and one selected coefficient copy $V_j$.
The quotient is identified with this $V_j$, with the Laurent
action specified by the word. If $h:V\to V$ is $L$-linear, the
induced map $M(w,h)$ acts as $h$ on each $V_j$.
Therefore the maps on endomorphism rings give
\begin{equation}\label{eq:splitmaps}
 \End_L(V)\xrightarrow{s}\End_B(M(w,V))
       \xrightarrow{\pi}\End_L(V),
 \qquad \pi s=1.
\end{equation}
In particular $\pi$ is a surjective unital homomorphism. The
corresponding functor for a string gives a unital $K$-algebra map
$\End_B(M(w))\to K$. 

\begin{proposition}\label{prop:stringpi}
Let $K$ be any field and $B$ a finite-dimensional string
$K$-algebra. If $G$ is an indecomposable endofinite $B$-module of
infinite $K$-dimension, then
\[
 \End_B(G)/J(\End_B(G))\cong K(T).
\]
If $d=\Endol_B(G)$, its full endomorphism ring satisfies the
identity \eqref{eq:mainpi}.
\end{proposition}
\begin{proof}
Put $E=\End_B(G)$ and $J=J(E)$. The ring $E$ is local, and
$J^d=0$ by Lemma~\ref{lem:radical}. Endofiniteness implies
$\Sigma$-pure-injectivity, so the preceding classification applies.

Suppose first that $G=M(w)$ is a string. Applying the matching
refined functor gives a unital $K$-algebra homomorphism
$\pi:E\to K$. It is onto because it sends multiplication by
$c\in K$ to multiplication by $c$ on $F_w(G)\cong K$.
Every proper two-sided ideal of a local ring is contained in its
Jacobson radical. Since $\ker\pi$ is maximal and the quotient is a
field, $\ker\pi=J$. Thus $E/J\cong K$ as a $K$-algebra.
Each simple $E$-module is isomorphic to $E/J$ and has
$K$-dimension one. The $E$-composition series of $G$ therefore
gives $\dim_KG=d$, contrary to its infinite dimension.

It follows that $G=M(w,V)$ is a band. If $n$ is the least period
of $w$, then $G$ has $n$ coefficient copies of $V$.
Finite-dimensional $V$ would give finite-dimensional $G$.

Consider a Pr\"ufer coefficient module. It can be written
\[
 V=L[q^{-1}]/L
\]
for an irreducible nonunit $q\in L$. Multiplication by $q$ on $V$
is surjective: a representative $a/q^r$ has the preimage
$a/q^{r+1}$. It has a nonzero kernel because the class of $1/q$
is nonzero and is killed by $q$.
The induced band endomorphism acts by this same map on all $n$
coefficient copies. It is surjective and noninjective, hence is
a nonunit of $E$. Lemma~\ref{lem:radical} makes it nilpotent,
which is impossible for a surjective endomorphism of a nonzero
module. Thus the Pr\"ufer case is excluded.

The remaining possibility is $V=K(T)$. An $L$-linear
endomorphism of $K(T)$ commutes with multiplication by every
nonzero polynomial and its inverse, so it is multiplication by
an element of $K(T)$. Hence
$\End_L(K(T))=K(T)$. The surjection in \eqref{eq:splitmaps}
now gives $E/J\cong K(T)$, since its kernel is again the unique
maximal ideal of $E$.

Every commutator in $E$ consequently belongs to $J$. A product
of $d$ commutators is zero because $J^d=0$.
The polynomial in \eqref{eq:mainpi} is nonzero over every field:
its expansion has $2^d$ distinct words, with coefficients $1$
or $-1$. Distinct words remain distinct in characteristic two.
It is therefore a polynomial identity of the full ring $E$.
\end{proof}

\section{A Noetherian domain with infinitely many split nodes}
\label{sec:ring}

\subsection{The nodal factor}

Fix a field $k$ and let $t$ be an indeterminate. Put
\[
 x=t(t-1),\qquad y=tx,\qquad C=k[x,y]\subset k[t].
\]

\begin{lemma}\label{lem:node}
There is an isomorphism
\[
 C\cong k[X,Y]/(Y^2-XY-X^3).
\]
For every extension field $K/k$, the same presentation over $K$
is an integral domain. The local ring
\[
 O_K=\bigl(K[X,Y]/(Y^2-XY-X^3)\bigr)_{(X,Y)}
\]
is a one-dimensional Noetherian domain with residue field $K$.
For every integer $d\geq1$,
\begin{equation}\label{eq:nodethickening}
 O_K/(XO_K+YO_K)^d
 \cong K[u,v]/(uv,u^d,v^d).
\end{equation}
\end{lemma}
\begin{proof}
The relation follows from
\[
 y^2-xy-x^3=x^2(t^2-t-x)=0.
\]
Over any field $K$, the polynomial $Z^2-Z-X$ is irreducible in
$K(X)[Z]$. Indeed, a root $r\in K(X)$ would satisfy $r^2-r=X$.
Let $v_\infty$ be the degree valuation at infinity, normalized by
$v_\infty(X)=-1$. If $v_\infty(r)\geq0$, then
$v_\infty(r^2-r)\geq0$. If $v_\infty(r)<0$, then the two summands
have different valuations, and
\[
 v_\infty(r^2-r)=2v_\infty(r),
\]
a negative even integer. Both cases contradict $v_\infty(X)=-1$.

Since $x=t(t-1)$ is transcendental over $k$, this irreducibility
shows that $1,t$ are linearly independent over $k(x)$.
Division by the monic polynomial $Y^2-XY-X^3$ reduces every
polynomial in $k[X,Y]$ to $a(X)+b(X)Y$.
If its value at $(x,y)$ vanishes, then
$a(x)+b(x)xt=0$. Linear independence over $k(x)$ forces
$a=b=0$. This proves the asserted kernel and presentation.
The same argument over $K$ gives the embedding into $K[t]$,
and hence the domain assertion.

The presentation is free of rank two over $K[X]$, with basis
$1,Y$. It is therefore integral over $K[X]$ and has Krull
dimension one. The ideal $(X,Y)$ is a nonzero
maximal ideal with residue field $K$. Localization there gives
the asserted one-dimensional Noetherian local domain.

We give a formal coordinate change over the integers. There is
a unique series $\alpha(X)=\sum_{r\geq1}a_rX^r\in X\Z[[X]]$
such that
\[
 \alpha(X)^2-\alpha(X)-X=0.
\]
Its coefficients are determined recursively by
\[
 a_1=-1,\qquad
 a_r=\sum_{j=1}^{r-1}a_ja_{r-j}\quad(r\geq2).
\]
Thus the equation and all its coefficients reduce to every field.
Set $\beta=1-\alpha$; then
$\alpha+\beta=1$ and $\alpha\beta=-X$.
In $K[[X,Y]]$ put
\begin{equation}\label{eq:coordinates}
 u=Y-X\alpha(X),\qquad v=Y-X\beta(X).
\end{equation}
It follows that
\[
 uv=Y^2-XY-X^3.
\]

The substitution is invertible. In fact
\[
 u-v=X(1-2\alpha(X))=:\phi(X),
 \qquad \phi(X)=X+O(X^2).
\]
A series with linear coefficient one has a unique compositional
inverse $\psi\in X\Z[[X]]$, obtained by solving for its
coefficients successively. The inverse substitution is
\[
 X=\psi(u-v),\qquad
 Y=u+\psi(u-v)\alpha(\psi(u-v)).
\]
All coefficients are integral, so the inverse works over every
$K$, including characteristic two. The substitution and its
inverse preserve the maximal ideals. It therefore induces
\[
 K[[X,Y]]/(Y^2-XY-X^3,(X,Y)^d)
 \cong K[[u,v]]/(uv,(u,v)^d).
\]

Finally, localization at $(X,Y)$ does not change the quotient
by its $d$th power: an element with nonzero constant term is
invertible modulo that power by a finite geometric series.
Power series modulo $(X,Y)^d$ are represented by polynomials
of degree less than $d$. Thus the left side is the quotient
of $O_K$ in \eqref{eq:nodethickening}.
On the right, $uv=0$ kills every mixed monomial, and
$(u,v)^d=(u^d,v^d)$ in the quotient by $uv$. The right side
is consequently $K[u,v]/(uv,u^d,v^d)$, as required.
\end{proof}

The same coordinate change gives
$\widehat{O_K}\cong K[[u,v]]/(uv)$.
For $d\geq2$, the algebra in \eqref{eq:nodethickening} has
basis
\[
 1,u,\ldots,u^{d-1},v,\ldots,v^{d-1}
\]
and dimension $2d-1$. Its quiver has one vertex and two loops,
with relations $uv,vu,u^d,v^d$. Each loop has at most one
allowed successor and predecessor, so this is a string algebra.
For $d=1$ the quotient is $K$.

\subsection{The infinite tensor product and its localization}

Let $t_1,t_2,\ldots$ be algebraically independent over $k$.
For every positive integer $i$ set
\[
 x_i=t_i(t_i-1),\qquad y_i=t_ix_i,\qquad C_i=k[x_i,y_i].
\]
Define
\begin{equation}\label{eq:A}
 A=\bigotimes_{i\geq1,k}C_i
   =k[x_i,y_i:i\geq1]\subset k[t_1,t_2,\ldots].
\end{equation}
The infinite tensor product means the union of the finite
tensor products, with the usual unit-preserving inclusions.
Each finite tensor product embeds into the polynomial ring
on the corresponding independent variables: tensoring
injective maps of vector spaces over a field preserves
injectivity. Hence \eqref{eq:A} is an embedding and $A$ is a domain.

Let
\[
 P_i=(x_i,y_i)A.
\]
Evaluation of the $i$th factor at its node gives
\[
 A/P_i\cong\bigotimes_{j\ne i,k}C_j,
\]
which embeds into $k[t_j:j\ne i]$ and is a domain.
Thus $P_i$ is prime. Each element of $A$ belongs to a tensor
product involving only finitely many factors; we call any such
finite set of indices a support for that element. If $a\ne0$
has support $F$ and $i\notin F$, evaluation of the $i$th factor
leaves $a$ unchanged. Consequently
\begin{equation}\label{eq:finitecharacter}
 \{i:a\in P_i\}\text{ is finite for every }0\ne a\in A.
\end{equation}

Set
\[
 S=A\setminus\bigcup_{i\geq1}P_i,\qquad
 R=S^{-1}A,\qquad \m_i=S^{-1}P_i.
\]
Since the $P_i$ are prime, $S$ is multiplicatively closed.
It contains $1$ and excludes $0$, so $R$ is a domain.

\begin{lemma}\label{lem:avoidance}
If an ideal $I\subset A$ is contained in none of the $P_i$,
then $I\cap S\ne\varnothing$.
\end{lemma}
\begin{proof}
Choose $0\ne a\in I$. The set $F=\{i:a\in P_i\}$ is finite.
If $F$ is empty, then $a\in I\cap S$.
Otherwise choose $b_i\in I\setminus P_i$ for every $i\in F$.
Let $H$ be a finite set containing supports for $a$ and all
the $b_i$. In particular $F\subset H$.
For $i\in H$ put
\[
 c_i=
 \begin{cases}
 b_i,&i\in F,\\
 a,&i\in H\setminus F.
 \end{cases}
\]
Then $c_i\in I\setminus P_i$ for every $i\in H$. Define
\[
 c=\sum_{i\in H}c_i\prod_{\substack{j\in H\\j\ne i}}x_j.
\]
This element belongs to $I$. Modulo a fixed $P_i$, all terms
except the $i$th vanish because they contain $x_i$.
The remaining term is nonzero: $A/P_i$ is a domain, the
image of $c_i$ is nonzero, and $x_j\notin P_i$ for $j\ne i$.
Thus $c\notin P_i$ for every $i\in H$.
In particular $c\ne0$. It has support in $H$, and therefore
also avoids every $P_i$ with $i\notin H$.
Hence $c\in I\cap S$.
\end{proof}

\begin{proposition}\label{prop:ring}
The ring $R$ is Noetherian of Krull dimension one, and
\begin{equation}\label{eq:spectrum}
 \Spec R=\{(0)\}\cup\{\m_i:i\geq1\},
\end{equation}
where the $\m_i$ are distinct maximal ideals.
If
\[
 K_i=\Frac\Bigl(\bigotimes_{j\ne i,k}C_j\Bigr),
\]
then
\begin{align}
 R_{\m_i}
 &\cong
 \bigl(K_i[X,Y]/(Y^2-XY-X^3)\bigr)_{(X,Y)},\label{eq:local}\\
 R/\m_i&\cong K_i,\label{eq:residue}\\
 R/\m_i^d&\cong K_i[u,v]/(uv,u^d,v^d)
       \quad(d\geq1).\label{eq:globalquotient}
\end{align}
\end{proposition}
\begin{proof}
If a prime $P\subset A$ is disjoint from $S$,
Lemma~\ref{lem:avoidance} shows that $P\subset P_i$ for some $i$.
The $P_i$ are pairwise incomparable, since
$x_i\in P_i\setminus P_j$ whenever $i\ne j$.
If a prime $P$ disjoint from $S$ contains $P_i$, avoidance
gives $P\subset P_j$ for some $j$. Incomparability forces
$j=i$ and $P=P_i$.
The prime-ideal correspondence for localization therefore
shows that the $\m_i$ are precisely the maximal ideals of
$R$, and that they are distinct.

For fixed $i$, every nonzero element of
$D_i=\bigotimes_{j\ne i,k}C_j$ is outside $P_i$.
Localizing first at these elements replaces $D_i$ by its
fraction field $K_i$. The remaining localization is at
$(X,Y)$ in the $i$th nodal factor. This proves
\[
 R_{\m_i}=A_{P_i}\cong
 \bigl(K_i[X,Y]/(Y^2-XY-X^3)\bigr)_{(X,Y)}.
\]
By Lemma~\ref{lem:node}, this is a one-dimensional Noetherian
local domain.

Let $\p$ be any prime of $R$ and choose $\m_i$ containing it.
A one-dimensional local domain has only its zero prime and
its maximal prime. Localization and contraction between
primes contained in $\m_i$ now give $\p=(0)$ or $\p=\m_i$.
The contraction of zero is zero because $R$ is a domain.
This proves \eqref{eq:spectrum}. Each $\m_i$ is nonzero,
so the dimension is exactly one.

We prove Noetherianity directly. Let $I$ be a nonzero ideal
of $R$ and choose $0\ne a\in I$. Write $a=a_0/s$ with
$a_0\in A$ and $s\in S$. The maximal ideals containing $a$
are exactly those $\m_i$ with $a_0\in P_i$, so only finitely
many contain $a$ by \eqref{eq:finitecharacter}.
At each of these finitely many maximal ideals choose a
finite set of elements of $I$ whose images generate
$I_{\m_i}$. Such a set exists because $R_{\m_i}$ is
Noetherian: any localized generator has a numerator in $I$,
and its denominator is a unit there.
Let $I_0\subset I$ be generated by $a$ and all the chosen
elements. At the listed maximal ideals,
$(I_0)_{\m_i}=I_{\m_i}$. At every other maximal ideal, $a$
is a unit, so both localized ideals are the whole local ring.

It follows that $(I/I_0)_{\m}=0$ at every maximal ideal.
A module with this property is zero. Indeed, if $z$ is a
nonzero element, its proper annihilator is contained in a
maximal ideal $\m$; the equality $z/1=0$ in the localization
would give an annihilator outside $\m$, a contradiction.
Thus $I=I_0$ is finitely generated. The zero ideal is also
finitely generated, proving that $R$ is Noetherian.

Taking the residue field in \eqref{eq:local} gives
\eqref{eq:residue}, because $\m_i$ is maximal.
For the power quotient, let $s\notin\m_i$.
Choose $t\in R$ such that $st\equiv1\pmod{\m_i}$ and put
$z=1-st\in\m_i$. Then
\[
 s\,t(1+z+\cdots+z^{d-1})=1-z^d\equiv1\pmod{\m_i^d}.
\]
Thus every element outside $\m_i$ is already invertible in
$R/\m_i^d$. The localization map therefore gives
\[
 R/\m_i^d\cong R_{\m_i}/(\m_iR_{\m_i})^d.
\]
Combining this with \eqref{eq:local} and
Lemma~\ref{lem:node} proves \eqref{eq:globalquotient}.
\end{proof}

\begin{remark}\label{rem:transcendence}
Since $t_i=y_i/x_i$ in $\Frac(A)$, the inclusions in
\eqref{eq:A} give
\[
 \Frac(R)=\Frac(A)=k(t_1,t_2,\ldots).
\]
Thus $R$ has infinite transcendence degree over $k$ and is
not a finitely generated $k$-algebra.
Each $R_{\m_i}$ has a two-dimensional cotangent space over
$K_i$ and dimension one, while $R_{(0)}$ is a field.
Consequently the regular locus of $\Spec R$ is $\{(0)\}$.
Every nonempty basic open subset contains all but finitely
many of the $\m_i$, by \eqref{eq:finitecharacter}; the
regular locus is therefore not open.
\end{remark}

\section{Generic modules of endolength two}\label{sec:witnesses}

Fix an index $i$, write $K=K_i$, and put $W=K(T)$.
By Proposition~\ref{prop:ring},
\[
 R/\m_i^2\cong B=K[u,v]/(u^2,uv,v^2).
\]
On $G_i=W\oplus W$ define
\begin{equation}\label{eq:moduleaction}
 u(a,b)=(0,a),\qquad v(a,b)=(0,Ta).
\end{equation}
These operators have all pairwise products zero, so they
define a $B$-module and hence an $R$-module.
For $c\in W$, let $m_c:W\to W$ denote multiplication by $c$.

\begin{proposition}\label{prop:witness}
The modules $G_i$ are pairwise nonisomorphic generic
$R$-modules of endolength two. Their full endomorphism rings are
\begin{equation}\label{eq:explicitend}
 E_i=\End_R(G_i)=
 \left\{
 \begin{pmatrix}m_a&0\\ h&m_a\end{pmatrix}
 :a\in W,\ h\in\End_K(W)
 \right\}.
\end{equation}
\end{proposition}
\begin{proof}
Every $R$-linear endomorphism is $B$-linear because $B$ is a
quotient of $R$, and hence is $K$-linear. Write a general
$K$-linear map on $W\oplus W$ as
\[
 f=\begin{pmatrix}P&Q\\ H&S\end{pmatrix},
 \qquad P,Q,H,S\in\End_K(W).
\]
The equation $fu=uf$ gives $Q=0$ and $S=P$.
With these conditions, $fv=vf$ is precisely
$Pm_T=m_TP$ and imposes no condition on $H$.
The operator $P$ therefore commutes with multiplication by
every polynomial in $T$. Nonzero polynomials act invertibly
on $W$, so $P$ commutes with their inverses as well.
It follows that $P$ is $W$-linear and equals $m_a$, where
$a=P(1)$. Conversely, all maps in \eqref{eq:explicitend}
commute with both operators in \eqref{eq:moduleaction}.
This proves the full endomorphism formula.

The subset $N_i$ given by $a=0$ is a two-sided ideal of
square zero, and $E_i/N_i\cong W$.
For $a\ne0$ the inverse matrix is
\[
 \begin{pmatrix}
 m_{a^{-1}}&0\\
 -m_{a^{-1}}h\,m_{a^{-1}}&m_{a^{-1}}
 \end{pmatrix}.
\]
An element of $N_i$ is nilpotent and is not a unit.
Thus $N_i$ is exactly the set of nonunits of $E_i$;
$E_i$ is local and $J(E_i)=N_i$.
Its only idempotents are zero and one, so $G_i$ is
indecomposable.

The chain
\[
 0\subset0\oplus W\subset W\oplus W
\]
is an $E_i$-composition series. Both nonzero factors carry
the full scalar action of $W$ on a one-dimensional
$W$-vector space and are therefore simple $E_i$-modules.
It follows that $\Endol_R(G_i)=2$.

The bottom summand is annihilated by $\m_i$, so its
$K$-subspaces are $R$-submodules. In particular,
\[
 0\oplus K\subsetneq0\oplus(K+KT)
 \subsetneq0\oplus(K+KT+KT^2)\subsetneq\cdots
\]
is a strictly increasing chain of $R$-submodules.
Hence $\ell_R(G_i)$ is infinite and $G_i$ is generic.

Finally, the action of $B$ on $G_i$ is faithful.
An element $c_0+c_1u+c_2v$ with $c_j\in K$ acts by
\[
 \begin{pmatrix}
 m_{c_0}&0\\m_{c_1+c_2T}&m_{c_0}
 \end{pmatrix}.
\]
It vanishes only when $c_0=0$ and $c_1+c_2T=0$.
Transcendence of $T$ gives $c_1=c_2=0$.
Thus $\Ann_R(G_i)=\m_i^2$. Its radical is $\m_i$, and the
maximal ideals $\m_i$ are distinct. Isomorphic modules have
equal annihilators, so the $G_i$ are pairwise nonisomorphic.
\end{proof}

\section{All generic endomorphism rings are PI}\label{sec:allgeneric}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $G$ be generic, put $E=\End_R(G)$, and let
$d=\ell_E(G)$. By Lemma~\ref{lem:support}, there is a prime
$\p$ for which the action factors through
$R_{\p}/\p^dR_{\p}$ with unchanged endomorphism ring.
Proposition~\ref{prop:ring} gives two possibilities.

If $\p=(0)$, then $G$ is a vector space over
$Q=\Frac(R)$ and $\End_R(G)=\End_Q(G)$.
A vector space of dimension greater than one decomposes
as a line and a nonzero complementary subspace; the same
is an $R$-module decomposition. Thus indecomposability gives
$\dim_QG=1$. Consequently $E=Q$ is commutative and satisfies
\eqref{eq:mainpi}.

Suppose that $\p=\m_i$. Proposition~\ref{prop:ring} gives
\[
 R_{\m_i}/(\m_iR_{\m_i})^d
 \cong R/\m_i^d
 \cong B_{i,d}:=K_i[u,v]/(uv,u^d,v^d).
\]
The full endomorphism ring, indecomposability and endolength
are unchanged. Since $R\to B_{i,d}$ is surjective, the
$R$-submodules and $B_{i,d}$-submodules of $G$ coincide.

The finite-dimensional local algebra $B_{i,d}$ has
nilpotent maximal ideal $(u,v)$ and unique simple module
$K_i$. Indeed, this maximal ideal annihilates a simple
module: otherwise its product with that module would be
the whole module, and iteration would contradict
nilpotence. A simple module is therefore a
one-dimensional $K_i$-vector space.
It follows that a $B_{i,d}$-module has finite composition
length if and only if it has finite $K_i$-dimension.
One direction follows by adding the dimensions of its
simple factors; the other follows because chains of
submodules are chains of subspaces in a finite-dimensional
vector space. As $G$ has infinite $R$-length, its
$K_i$-dimension is infinite.

For $d=1$ the algebra $B_{i,1}$ is the field $K_i$, whose
only nonzero indecomposable module is a one-dimensional
vector space. Thus this case cannot occur.
For $d\geq2$, the algebra $B_{i,d}$ is a string algebra
by Section~\ref{sec:ring}.
Proposition~\ref{prop:stringpi} applies and shows that
$E/J(E)\cong K_i(T)$ and that $E$ satisfies
\eqref{eq:mainpi}.

Every generic endomorphism ring is therefore PI.
Proposition~\ref{prop:witness} supplies infinitely many
generic isomorphism classes of endolength two, so $R$ is
not generically tame. The assertion just proved makes
$R$ not generically wild. Together with
Proposition~\ref{prop:ring}, this proves
Theorem~\ref{thm:main}.
\end{proof}

\endgroup

\clearpage
\part{Ringel's matrix problem}
\begingroup
\StartPart{part2}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\crr}{\operatorname{cr}}
\section{Introduction}\label{sec:introduction}

Throughout, $k$ is an algebraically closed field. Algebras are
finite-dimensional associative unital $k$-algebras, and modules are
finite-dimensional unital left modules. For an algebra $A$ and an
$A$-module $M$, let $\rho_M:A\to\End_k(M)$ denote the action.
The module is faithful if $\rho_M$ is injective. Choosing a basis
$\mathcal B=(b_1,\ldots,b_m)$ of $A$ and a basis of $M$ gives the matrices
$\rho_M(b_1),\ldots,\rho_M(b_m)$. Matrix normal-form questions ask how
small their coefficient set can be when $\mathcal B$ is fixed and the
module basis is allowed to vary.

The finite representation type case motivates this question.
Bautista, Gabriel, Roiter and Salmer\'on established the
multiplicative-basis theorem for basic representation-finite algebras
\cite{BGRS1985}. This concerns bases of the algebra and the resulting
combinatorial description of multiplication. In 1998 Ringel proved
that exceptional representations of finite acyclic quivers are tree
modules \cite{Ringel1998}. A module is exceptional if its
endomorphism ring is $k$ and all its positive-degree self-extension
groups vanish. In a tree
basis the nonzero arrow coefficients connect the basis vectors in a
tree. Starting at one vertex and successively rescaling neighbouring
basis vectors makes all these coefficients equal to $1$.
Dr\"axler subsequently
gave an algorithm producing $0$--$1$ normal forms for representations
of representation-finite algebras \cite{Draxler2001}.
For tame algebras, indecomposables of a fixed dimension occur in
finitely many one-parameter families, together with finitely many
remaining isomorphism classes. The parameter makes a corresponding
matrix question natural: can the constants still be restricted to
$0$ and $1$, with one scalar recording the module?

Ringel's canonical and tubular algebra theory provides a setting in
which these families can be studied explicitly \cite{Ringel1984,Ringel1990}.
Crawley--Boevey proved that, for a tame algebra and a fixed dimension,
all but finitely many isomorphism classes of indecomposables belong to
homogeneous tubes \cite{CrawleyBoevey1988}; this formulation is also
recalled in \cite[\S1]{Ringel2002}.
A homogeneous tube is a stable component of the Auslander--Reiten
quiver of rank one, with translation-quiver shape
$\mathbb Z A_\infty/\langle\tau\rangle$, where $\tau$ is the
Auslander--Reiten translation.
It is \emph{faithful} when the intersection of the annihilators of its
modules is zero, where $\ann_A M=\{a\in A:aM=0\}$.
Tubular algebras are tame algebras of linear growth
\cite[Proposition~2.4(iii)]{Skowronski1997}; Ringel includes them among
the algebras with a faithful homogeneous tube \cite[\S2]{Ringel2002}.

In his ICRA9 lectures in Beijing in 2000, published in 2002, Ringel
posed the following question \cite[Problem~8]{Ringel2002}. Suppose that
$A$ is tame and has a faithful homogeneous tube. Can one choose a
basis $\mathcal B$ of $A$ such that every indecomposable $A$-module has
a basis for which, among all entries of all the matrices
$\rho_M(b)$ with $b\in\mathcal B$, at most one entry lies outside
$\{0,1\}$? The discussion preceding the question also suggests the
following more permissive requirement:
\begin{equation}\label{eq:alphabet}
 \text{every entry of every }\rho_M(b),\ b\in\mathcal B,
 \text{ belongs to }\{0,1,s\}\text{ for some }s\in k.
\end{equation}
Here the scalar $s$ and the basis of $M$ may depend on $M$;
the basis $\mathcal B$ is chosen once for the algebra. In
\eqref{eq:alphabet}, the value $s$ may occur in arbitrarily many
positions.

Subsequent explicit constructions concern several parts of the
representation theory of canonical algebras. Kussin and Meltzer
constructed indecomposable modules over domestic canonical algebras,
with $0$--$1$ arrow matrices for the preprojective and preinjective
modules in characteristic different from $2$ \cite{KussinMeltzer2007}.
Komoda and Meltzer completed the
characteristic-two construction for modules of ranks $6$ and $-6$
in type $(2,3,5)$ \cite{KomodaMeltzer2008}.
For tubular canonical algebras, Meltzer obtained finite coefficient
sets for exceptional modules, depending on the algebra parameter
in type $(2,2,2,2)$ \cite{Meltzer2007}.
Dowbor, Meltzer and Mr\'oz developed algorithms for indecomposables
in exceptional tubes \cite{DMM2010} and for homogeneous
modules, first at integral slopes \cite{DMM2014Integral} and then at
all slopes \cite{DMM2014}. The latter construction uses bimodules over
localizations of a polynomial ring and specializes their coefficients
at Jordan matrices. Thus the coefficient functions and the constants
of the algebra enter the normal forms.

\begin{theorem}\label{thm:main}
For every algebraically closed field $k$, there is a sixteen-dimensional
tubular $k$-algebra $A$ with a faithful homogeneous tube and a family
$(M_t)_{t\in k}$ of pairwise nonisomorphic faithful indecomposable
modules of dimension twelve such that the following holds. For every
basis $\mathcal B$ of $A$, only finitely many $M_t$ admit a basis and a
scalar $s\in k$ satisfying \eqref{eq:alphabet}.
\end{theorem}

This gives a negative answer to Problem~8, including the formulation
that allows the extra scalar to repeat. The algebra is canonical of
weight type $(2,2,2,2)$, with a parameter of degree seven over the prime
subfield. Its presentation and the matrices of $M_t$ are given in
Section~\ref{sec:family}.

The proof has two algebraic steps. First, if infinitely many pairwise
nonisomorphic faithful modules of a fixed dimension admit matrices
satisfying \eqref{eq:alphabet} for one fixed algebra basis, then the
algebra has a form over the prime subfield. A finite set of symbolic matrix patterns
reduces this assertion to polynomial identities of degree at most two.
Second, the products of radical spaces in the canonical algebra
recover four lines in a two-dimensional space. Their cross-ratio
recovers the parameter up to six possible values. A prime-field form
would therefore give that parameter at most six Galois conjugates.

For the original restriction to one exceptional \emph{position}, a
smaller algebra suffices.

\begin{theorem}\label{thm:kronecker}
Let $\Lambda$ be the Kronecker algebra over $k$. Put $n=2$ if
$\operatorname{char}k\ne2$, and $n=3$ if $\operatorname{char}k=2$.
There is a family $(R_n(t))_{t\in k}$ of pairwise nonisomorphic faithful
indecomposable $\Lambda$-modules of dimension $2n$ such that, for every
basis of $\Lambda$, only finitely many members admit action matrices
with at most one entry outside $\{0,1\}$ in total.
The algebra $\Lambda$ is tame and has a faithful homogeneous tube.
\end{theorem}

Section~\ref{sec:kronecker} proves this statement by taking
$n\times n$ minors of the arrow pencil. A single exceptional position makes each
minor affine in its value, whereas three distinct members of the
resulting family of binary forms are linearly independent.

\section{Finite matrix patterns and forms}\label{sec:descent}

Let $F\subseteq k$ be a subfield. An \emph{$F$-form} of a $k$-algebra
$A$ is a finite-dimensional unital $F$-algebra $A_0$ with a unital
$k$-algebra isomorphism $k\otimes_F A_0\simeq A$.
Write $\Mat_d(F)$ for the $d\times d$ matrices over $F$ and $I_d$
for the identity matrix of size $d$.

\begin{lemma}\label{lem:threevalues}
Let $d\ge1$, let $\mathcal B=(b_1,\ldots,b_m)$ be a basis of $A$, let $T$ be
an indeterminate, and let $C_i,D_i\in\Mat_d(F)$ with
\[
 P_i(T)=C_i+TD_i\in\Mat_d(F[T])\qquad(1\le i\le m).
\]
Suppose that for three distinct scalars $s\in k$ the assignments
$b_i\mapsto P_i(s)$ define unital representations of $A$, and that
one of these representations is faithful. Then the $F$-span of
$\mathcal B$ is an $F$-form of $A$.
\end{lemma}

\begin{proof}
Write the multiplication and the identity in the given basis as
\[
 b_i b_j=\sum_{\ell=1}^m c_{ij}^{\ell}b_\ell,
 \qquad
 1_A=\sum_{\ell=1}^m z_\ell b_\ell,
 \qquad c_{ij}^{\ell},z_\ell\in k.
\]
For each pair $i,j$, every entry of
\[
 P_i(T)P_j(T)-\sum_{\ell=1}^m c_{ij}^{\ell}P_\ell(T)
\]
is a polynomial of degree at most two over $k$ and vanishes at the
three scalars. It is therefore zero. Comparing the constant, linear
and quadratic coefficients gives
\begin{align}
 \sum_\ell c_{ij}^{\ell}C_\ell&=C_iC_j,\label{eq:constant}\\
 \sum_\ell c_{ij}^{\ell}D_\ell&=C_iD_j+D_iC_j,\label{eq:linear}\\
 D_iD_j&=0.\label{eq:quadratic}
\end{align}
Let $\operatorname{vec}$ list the entries of a matrix as a column in a fixed order,
and form the $2d^2\times m$ matrix over $F$
\[
 H=\begin{pmatrix}
 \operatorname{vec}C_1&\cdots&\operatorname{vec}C_m\\
 \operatorname{vec}D_1&\cdots&\operatorname{vec}D_m
 \end{pmatrix}.
\]
If $x=(x_1,\ldots,x_m)^{\mathsf t}\in k^m$ satisfies $Hx=0$, then
$\sum_\ell x_\ell P_\ell(s)=0$ at the faithful specialization.
Faithfulness implies $\sum_\ell x_\ell b_\ell=0$, and the basis
property gives $x=0$. Thus $H$ has column rank $m$. Choose $m$ rows
whose square submatrix $H_0$ has nonzero determinant. Since $H_0$ has
entries in $F$, its inverse also has entries in $F$.

Equations \eqref{eq:constant}--\eqref{eq:linear} say that the column
$(c_{ij}^{1},\ldots,c_{ij}^{m})^{\mathsf t}$ solves a system with
coefficient matrix $H$ and right side in $F^{2d^2}$. Restricting to
the chosen rows and multiplying by $H_0^{-1}$ proves
$c_{ij}^{\ell}\in F$ for every $i,j,\ell$.

Unitality similarly gives
$\sum_\ell z_\ell P_\ell(s)=I_d$ at the three scalars. The entries
are polynomials of degree at most one, so
\[
 \sum_\ell z_\ell C_\ell=I_d,
 \qquad
 \sum_\ell z_\ell D_\ell=0.
\]
The same invertible submatrix shows that all $z_\ell$ belong to $F$.
Consequently $A_0=\sum_\ell F b_\ell$ is closed under multiplication
and contains $1_A$. Its associativity is inherited from $A$, and the
map $k\otimes_F A_0\to A$, $a\otimes x\mapsto ax$, is an
isomorphism because $\mathcal B$ is a basis on both sides.
\end{proof}

\begin{corollary}\label{cor:finitepatterns}
Suppose that $A$ has no $F$-form. Fix a basis $\mathcal B$ of $A$, a
positive integer $d$, and a finite subset $S\subset F$. Only finitely
many isomorphism classes of faithful $d$-dimensional $A$-modules admit
a basis in which all the matrices of $\mathcal B$ have entries in
$S\cup\{s\}$ for some $s\in k$.
\end{corollary}

\begin{proof}
Replace each matrix entry by either its value in $S$ or the symbol
$T$. There are finitely many resulting $m$-tuples of symbolic
matrices, and each has the form used in Lemma~\ref{lem:threevalues}.
For a fixed tuple and a fixed scalar $s$, specialization specifies
one action on $k^d$, hence one isomorphism class. If three different
faithful isomorphism classes used the same tuple, their specialization
scalars would be distinct. Lemma~\ref{lem:threevalues} would then
give an $F$-form. Thus each tuple accounts for at most two of the
isomorphism classes in question, proving finiteness.
\end{proof}

\section{A canonical algebra and its faithful modules}\label{sec:family}

Fix $\alpha\in k\setminus\{0,1\}$. Let $Q$ have vertices
$0,1,2,3,4,\infty$ and arrows
\[
 x_i:0\longrightarrow i,
 \qquad y_i:i\longrightarrow\infty
 \qquad(1\le i\le4).
\]
Products of paths are composed from right to left. Put $p_i=y_i x_i$
and define
\begin{equation}\label{eq:algebra}
 A_\alpha=kQ/(p_3-p_2+p_1,\ p_4-p_2+\alpha p_1).
\end{equation}
We use the same symbols for paths and their residue classes in
$A_\alpha$. Denote the vertex idempotents by $e_v$.

\begin{lemma}\label{lem:basis}
The algebra $A_\alpha$ has the basis
\begin{equation}\label{eq:canonicalbasis}
 e_0,e_1,e_2,e_3,e_4,e_\infty,\quad
 x_1,x_2,x_3,x_4,\quad y_1,y_2,y_3,y_4,\quad p_1,p_2.
\end{equation}
Its radical $J$ is spanned by the arrows and $p_1,p_2$; moreover
$J^2=kp_1\oplus kp_2$, $J^3=0$, and $A_\alpha/J\simeq k^6$.
\end{lemma}

\begin{proof}
The quiver has six paths of length zero, eight of length one and four
of length two, and no longer paths. Multiplying either defining
relation by an arrow gives zero. Multiplying by a vertex idempotent
either leaves it unchanged or gives zero. Hence the relation ideal is
exactly the two-dimensional span of the displayed relations; they
are independent because their respective $p_3$ and $p_4$ coefficients
are $1$ and their other $p_3,p_4$ coefficients are zero. Eliminating
$p_3,p_4$ gives \eqref{eq:canonicalbasis}.
The span of the positive-length paths is a nilpotent ideal with the
stated powers and quotient $k^6$. A nilpotent ideal lies in the
Jacobson radical, and a semisimple quotient has zero radical.
These two facts identify this ideal with $J$.
\end{proof}

For $t\in k$, set
\[
 N=\begin{pmatrix}0&1\\0&0\end{pmatrix},
 \qquad J_t=tI_2+N.
\]
Define $M_t$ by assigning $k^2$ to each vertex and the following
matrices to the arrows:
\begin{equation}\label{eq:family}
 x_i=I_2\quad(1\le i\le4),\qquad
 y_1=I_2,\quad y_2=J_t,\quad
 y_3=J_t-I_2,\quad y_4=J_t-\alpha I_2.
\end{equation}
The two relations act as
$(J_t-I_2)-J_t+I_2=0$ and
$(J_t-\alpha I_2)-J_t+\alpha I_2=0$, respectively, so these matrices
define a module of dimension twelve.

\begin{proposition}\label{prop:family}
Every $M_t$ is faithful and indecomposable. The modules $M_t$ and
$M_u$ are isomorphic precisely when $t=u$.
\end{proposition}

\begin{proof}
Order the six vertex spaces as $0,1,2,3,4,\infty$. Each vertex
idempotent acts on a different diagonal block. The eight arrow
matrices occupy eight distinct off-diagonal blocks, and all eight
are nonzero: each of $J_t$, $J_t-I_2$ and $J_t-\alpha I_2$ has
upper-right entry $1$. The remaining two basis elements $p_1,p_2$
occupy the block from $0$ to $\infty$, where they act as $I_2,J_t$.
These matrices are independent, since $aI_2+bJ_t=0$ first gives
$b=0$ from the upper-right entry, then $a=0$ from a diagonal entry.
Thus all sixteen basis elements in \eqref{eq:canonicalbasis} have
linearly independent action matrices. The action is injective.

An endomorphism respects the vertex spaces because it commutes with
the $e_v$. The identity maps $x_i$ identify its components at $0$
and $i$, and $y_1=I_2$ identifies the components at $1$ and
$\infty$. Therefore every component is a single matrix $X$.
The remaining arrow equations say $XN=NX$. If
$X=\left(\begin{smallmatrix}r&s\\u&v\end{smallmatrix}\right)$, then
\[
 XN-NX=\begin{pmatrix}-u&r-v\\0&u\end{pmatrix}.
\]
It follows that
\[
 \End_{A_\alpha}(M_t)=\{rI_2+sN:r,s\in k\}
 \simeq k[\varepsilon]/(\varepsilon^2).
\]
An element of this ring is invertible exactly when $r\ne0$, since
then its inverse is $r^{-1}I_2-sr^{-2}N$. The ring is local, with
unique maximal ideal $kN$. If $e^2=e$, then $e$ and $1-e$ cannot
both belong to this ideal, so one is a unit. The identity
$e(1-e)=0$ gives $e=1$ or $e=0$, respectively.
A nontrivial direct-sum decomposition of $M_t$ would give a
nontrivial projection idempotent, so $M_t$ is indecomposable.

The same identity-arrow equations show that an isomorphism
$M_t\to M_u$ consists of one invertible matrix $X$ at every vertex,
with $XJ_t=J_uX$. Similar matrices have the same eigenvalues, while
$J_t$ has the unique eigenvalue $t$ and $J_u$ has the unique
eigenvalue $u$. Hence $t=u$. The converse follows from the definition.
\end{proof}

\begin{proposition}\label{prop:tube}
The algebra $A_\alpha$ is tubular and tame and has a faithful
homogeneous tube.
\end{proposition}

\begin{proof}
Presentation \eqref{eq:algebra} is the canonical presentation with
four arms of length two and four distinct marked points
$\infty,0,1,\alpha$; thus its weight type is $(2,2,2,2)$.
This is one of the tubular canonical types
\cite{Ringel1984,Ringel1990}; see also the definition and list in
\cite[\S2.2]{DMM2014}. The tameness theorem for tubular algebras
applies over every algebraically closed field
\cite[Proposition~2.4(iii)]{Skowronski1997}.

The field $k$ is infinite: a finite field with $q$ elements cannot
be algebraically closed, since $X^q-X-1$ has no root in it.
Proposition~\ref{prop:family} therefore gives infinitely many
faithful indecomposable modules of dimension twelve.
The fixed-dimension homogeneous-tube theorem of Crawley--Boevey
\cite{CrawleyBoevey1988,Ringel2002} places all but finitely many of
their isomorphism classes in homogeneous tubes. Choose one such
module $M_t$ and its tube $\mathcal T$. Then
\[
 \bigcap_{X\in\mathcal T}\ann_{A_\alpha}X
 \ \subseteq\ \ann_{A_\alpha}M_t=0,
\]
which proves that $\mathcal T$ is faithful.
\end{proof}

\section{Four lines and the field of definition}\label{sec:forms}

The multiplication of $A_\alpha$ determines a four-line configuration
independent of the chosen vertex idempotents.

\begin{lemma}\label{lem:conjugacy}
Let $R$ be a unital algebra with a nilpotent ideal $I$. Suppose that
$(e_v)_v$ and $(f_v)_v$ are complete systems of pairwise orthogonal
idempotents and that $e_v-f_v\in I$ for every $v$. There is a unit
$u\in1+I$ such that $f_v=ue_vu^{-1}$ for every $v$.
\end{lemma}

\begin{proof}
Put $u=\sum_v f_v e_v$. Modulo $I$, this sum equals
$\sum_v e_v^2=1$, so $u=1+h$ with $h\in I$. If $I^r=0$, the
finite sum $\sum_{j=0}^{r-1}(-h)^j$ is its inverse. Orthogonality
gives $f_vu=f_ve_v=ue_v$, which proves the assertion.
\end{proof}

The six simple factors of $A_\alpha/J$ are the vertices. The
dimensions of
$e_w(J/J^2)e_v$, where the idempotents act through their residue
classes, recover the arrows $v\to w$: the dimension is one for
$(v,w)=(0,i),(i,\infty)$, $1\le i\le4$, and zero otherwise.
Consequently the unique source $0$ and the unique sink $\infty$
are intrinsic; the four middle vertices can be permuted.
Inside the two-dimensional space
\[
 W=e_\infty J^2e_0=kp_1\oplus kp_2
\]
consider the four multiplication images
\begin{equation}\label{eq:lines}
 L_i=(e_\infty J e_i)(e_iJ e_0)\subset W\qquad(1\le i\le4),
\end{equation}
where a product of subspaces means the span of all products of their
elements. The defining relations give
\begin{equation}\label{eq:linecoordinates}
 L_1=kp_1,\quad L_2=kp_2,\quad
 L_3=k(-p_1+p_2),\quad L_4=k(-\alpha p_1+p_2).
\end{equation}
They are distinct because $\alpha\ne0,1$.
Changing the lifts of the six residue idempotents conjugates all
these spaces by the same unit, by Lemma~\ref{lem:conjugacy}.
An algebra isomorphism preserves the radical, its powers and
multiplication. It therefore identifies the unordered configuration
$\{L_1,L_2,L_3,L_4\}$ up to a single linear isomorphism of $W$.

For four distinct lines in a two-dimensional space, choose nonzero
vectors $v_i\in L_i$ and coordinates on the space. Define
\begin{equation}\label{eq:crossratio}
 \crr(L_1,L_2,L_3,L_4)
 =\frac{\det(v_1,v_3)\det(v_2,v_4)}
 {\det(v_2,v_3)\det(v_1,v_4)}.
\end{equation}
The denominators are nonzero because the lines are distinct.
Rescaling a vector multiplies numerator and denominator by the same
factor, and changing coordinates multiplies both by the square of
the coordinate-change determinant. Thus \eqref{eq:crossratio} is
well defined. Its value differs from $0$ and $1$: the numerator is
nonzero, and expansion of the determinants gives
\[
 \det(v_1,v_3)\det(v_2,v_4)-\det(v_2,v_3)\det(v_1,v_4)
 =\det(v_1,v_2)\det(v_3,v_4)\ne0.
\]
In the basis $p_1,p_2$, the four vectors
$(1,0),(0,1),(-1,1),(-\alpha,1)$ have respective determinants in
the numerator and denominator equal to $1,\alpha,1,1$. Hence
\begin{equation}\label{eq:alpha}
 \crr(L_1,L_2,L_3,L_4)=\alpha.
\end{equation}

For $c\ne0,1$, put
\begin{equation}\label{eq:orbit}
 \mathcal H(c)=
 \left\{c,1-c,\frac1c,\frac1{1-c},
             \frac{c-1}{c},\frac{c}{c-1}\right\}.
\end{equation}
These are precisely the possible cross-ratios after reordering the
four lines, with repetitions allowed among the six displayed values.
Any ordered quadruple can be carried, by choosing coordinates and
rescaling its vectors, to
$(1,0),(0,1),(-1,1),(-c,1)$: the first two lines give coordinates,
the third has both coordinates nonzero and fixes their relative
scale, and \eqref{eq:crossratio} then fixes the fourth.
Formula \eqref{eq:crossratio} shows that the adjacent transpositions
$(12)$ and $(34)$ send $c$ to $1/c$, while $(23)$ sends it to $1-c$.
These transpositions generate all permutations. The two transformations
$c\mapsto1/c$ and $c\mapsto1-c$ generate exactly the six rational
functions in \eqref{eq:orbit}: applying either transformation to
that list permutes it, and successive applications produce each
listed function. This proves the assertion.

\begin{proposition}\label{prop:degree}
Let $F$ be the prime subfield of $k$. If $A_\alpha$ has an $F$-form,
then $\alpha$ is algebraic over $F$ and $[F(\alpha):F]\le6$.
\end{proposition}

\begin{proof}
Suppose that $k\otimes_F A_0\simeq A_\alpha$ for a unital
$F$-algebra $A_0$. Let $K$ be the subfield of elements of $k$
algebraic over $F$. This field is algebraically closed: a root in
$k$ of a polynomial over $K$ is algebraic over the field generated
by its finitely many coefficients over $F$, and is therefore
algebraic over $F$. Put $B=K\otimes_F A_0$ and $I=\rad B$.

Artin--Wedderburn theory over the algebraically closed field $K$
gives $B/I\simeq\prod_j\Mat_{r_j}(K)$. The ideal $I$ is
nilpotent. Its extension $k\otimes_K I$ is nilpotent as well, and
the quotient after extension is $\prod_j\Mat_{r_j}(k)$, which is
semisimple. The same radical argument as in Lemma~\ref{lem:basis}
gives
\begin{equation}\label{eq:basechange}
 \rad(k\otimes_K B)=k\otimes_K I,
 \qquad (k\otimes_K I)^r=k\otimes_K I^r\quad(r\ge1).
\end{equation}
For the second equality, products of simple tensors give one
inclusion, and
$a\otimes(x_1\cdots x_r)=(a\otimes x_1)(1\otimes x_2)
\cdots(1\otimes x_r)$ gives the other. Comparison with
$A_\alpha/J\simeq k^6$ forces six factors and $r_j=1$ for every
$j$. Thus $B/I\simeq K^6$.

Lift its six coordinate idempotents to a complete orthogonal
system in $B$. If $a^2-a\in I^r$, replacing $a$
by $a'=3a^2-2a^3$ preserves its residue and gives
\[
 (a')^2-a'=(a^2-a)^2(4a^2-4a-3)\in I^{2r}.
\]
Iteration produces an idempotent because $I$ is nilpotent.
After lifting the first idempotent $e$, lift the next one in
$(1-e)B(1-e)$; the map of this corner onto its quotient corner is
surjective, by multiplying any lift on both sides by $1-e$, and
its kernel is $(1-e)I(1-e)$, a nilpotent ideal. Repeating this
procedure and taking the last idempotent to be the complement
produces orthogonality and sum one. Each lift is primitive: a
decomposition into orthogonal idempotents would reduce to such a
decomposition of a coordinate idempotent, forcing one summand into
the nilpotent ideal, where an idempotent must be zero. Their
extensions to $k$ remain primitive by the same argument in the
quotient $k^6$.

Label these lifts $e_0,e_1,e_2,e_3,e_4,e_\infty$ according to
the arrow incidence after extension. Indeed, field extension
identifies $k\otimes_K(e_w I^r e_v)$ with
$e_w(k\otimes_K I^r)e_v$, and similarly for $I/I^2$.
It preserves dimensions, since it preserves linear independence.
Together with \eqref{eq:basechange}, this recovers over $K$ the
same unique source, unique sink and four middle vertices.
The multiplication maps are the linear maps
\[
 (e_\infty I e_i)\otimes_K(e_i I e_0)
 \longrightarrow e_\infty I^2e_0,\qquad x\otimes y\longmapsto xy.
\]
Their scalar extensions are the corresponding maps for $A_\alpha$.
Their images commute with extension because a matrix representing
a linear map has the same rank over a field extension. Consequently
\[
 W_B=e_\infty I^2e_0,\qquad
 L_i^B=(e_\infty I e_i)(e_i I e_0)
\]
are a two-dimensional $K$-space and four distinct $K$-lines in it.

Choose an ordering of the middle vertices and let
$c=\crr(L_1^B,L_2^B,L_3^B,L_4^B)\in K$.
An isomorphism $k\otimes_K B\simeq A_\alpha$, followed by the
simultaneous conjugation of Lemma~\ref{lem:conjugacy}, identifies
their unordered four-line configurations. Equations
\eqref{eq:alpha}--\eqref{eq:orbit} yield
\begin{equation}\label{eq:cequiv}
 c\in\mathcal H(\alpha),\qquad F(c)=F(\alpha).
\end{equation}
The field equality follows because each of the six rational
functions is invertible by another function on the same list,
all defined over $F$. In particular, $\alpha$ is algebraic over
$F$, since $c\in K$.

For each $\sigma\in\Gal(K/F)$, the map
\[
 \sigma_B:B\longrightarrow B,\qquad
 a\otimes x\longmapsto\sigma(a)\otimes x
\]
is a $\sigma$-semilinear algebra automorphism. It preserves $I$,
its powers and multiplication. On the six simple factors it
fixes the source and sink and permutes the middle vertices. Write
$\pi$ for this permutation of the six vertices, with $\pi(0)=0$
and $\pi(\infty)=\infty$. The idempotents $\sigma_B(e_v)$ and $e_{\pi(v)}$ have
the same residues after matching labels. Lemma~\ref{lem:conjugacy}
therefore supplies a single unit $u$ with
$\sigma_B(e_v)=u e_{\pi(v)}u^{-1}$ for every $v$.
The map $x\mapsto u^{-1}\sigma_B(x)u$ restricts to a
$\sigma$-semilinear bijection of $W_B$ which carries $L_i^B$
onto $L_{\pi(i)}^B$.

In coordinates, such a semilinear map has the form
$v\mapsto T\sigma(v)$ for an invertible matrix $T$ over $K$.
Each determinant in \eqref{eq:crossratio} is transformed into
$\det(T)$ times its image under $\sigma$. Cancellation therefore
gives
\[
 \sigma(c)=\crr(L_{\pi(1)}^B,L_{\pi(2)}^B,
                         L_{\pi(3)}^B,L_{\pi(4)}^B)
 \in\mathcal H(c).
\]
The prime field $F$ is perfect. Hence the minimal polynomial of
$c$ over $F$ is separable, and its roots are precisely the images
of $c$ under $\Gal(K/F)$: each embedding of the finite separable
extension $F(c)$ into the algebraic closure extends to an
automorphism of that algebraic closure. Thus the number of these
images is $[F(c):F]$, which is at most six by \eqref{eq:orbit}.
Equation \eqref{eq:cequiv} completes the proof.
\end{proof}

\begin{lemma}\label{lem:seven}
Every algebraically closed field contains an element of degree
seven over its prime subfield.
\end{lemma}

\begin{proof}
In characteristic zero, take a root of $X^7-2$, which is irreducible
over $\mathbb Q$ by Eisenstein's criterion at $2$.
In characteristic $p>0$, the roots in $k$ of $X^{p^7}-X$ are
distinct, since the derivative is $-1$. They form a field: the
$p^7$-power map preserves sums and products, and a nonzero root
has an inverse satisfying the same equation. This field has
$p^7$ elements and contains $\mathbb F_p$; its dimension over
$\mathbb F_p$ is therefore seven. Choose an element outside
$\mathbb F_p$. The degree of the subfield it generates divides
seven by the tower formula and is greater than one, so equals
seven.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $F$ be the prime subfield of $k$, and choose $\alpha$ of degree
seven over $F$ by Lemma~\ref{lem:seven}. In particular,
$\alpha\ne0,1$. Take $A=A_\alpha$ and the family
\eqref{eq:family}. Lemma~\ref{lem:basis} gives $\dim_k A=16$;
Propositions~\ref{prop:family} and \ref{prop:tube} give the stated
module properties, tameness and the faithful homogeneous tube.
Proposition~\ref{prop:degree} shows that $A$ has no $F$-form.
Apply Corollary~\ref{cor:finitepatterns} with $S=\{0,1\}$ and
$d=12$ to each basis $\mathcal B$ of $A$. It gives the required
finiteness. Since $k$ is infinite, for every $\mathcal B$ there is
an $M_t$ for which \eqref{eq:alphabet} fails in every module
basis and for every scalar $s$.
\end{proof}

\section{One exceptional entry for the Kronecker algebra}\label{sec:kronecker}

Let $\Lambda$ be the path algebra of the quiver with two vertices
$1,2$ and two arrows $a,b:1\to2$. It has basis $e_1,e_2,a,b$ and
dimension four. For $n\ge2$, let $N_n$ be the $n\times n$ matrix
whose superdiagonal entries are $1$ and whose other entries are
zero, and put $J_n(t)=tI_n+N_n$. Define
\[
 R_n(t)=(k^n,k^n;\ a=I_n,\ b=J_n(t)).
\]

\begin{lemma}\label{lem:kroneckerfamily}
For fixed $n\ge2$, the modules $R_n(t)$ are faithful,
indecomposable and pairwise nonisomorphic as $t$ varies in $k$.
\end{lemma}

\begin{proof}
The two vertex idempotents act on distinct diagonal blocks, and
the arrows act in the block from vertex $1$ to vertex $2$ as
$I_n,J_n(t)$. These last two matrices are independent: their
superdiagonal and diagonal entries successively determine the
two coefficients of a linear relation to be zero. Thus the
four basis elements of $\Lambda$ have independent action matrices.

The identity arrow forces an endomorphism to have the same matrix
$X$ at the two vertices, and the second arrow requires
$XN_n=N_nX$. If $v$ is the last standard basis vector, then
$v,N_nv,\ldots,N_n^{n-1}v$ form a basis. Write $Xv=f(N_n)v$ for
the unique polynomial $f$ of degree less than $n$. Commutation
implies $XN_n^jv=f(N_n)N_n^jv$ for every $j$, so $X=f(N_n)$.
Consequently
\[
 \End_\Lambda(R_n(t))\simeq k[z]/(z^n).
\]
This ring is local: a polynomial class is invertible precisely
when its constant term is nonzero, by a finite geometric-series
inverse. Its only idempotents are $0,1$, so the module is
indecomposable. An isomorphism between two members would give
a similarity between their Jordan matrices. The unique
eigenvalue determines $t$, proving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kronecker}]
Fix an arbitrary basis $\mathcal B=(b_1,b_2,b_3,b_4)$ of
$\Lambda$ and write
\[
 a=\sum_{i=1}^4 a_i b_i,\qquad
 b=\sum_{i=1}^4 d_i b_i
 \qquad(a_i,d_i\in k).
\]
Suppose that infinitely many $R_n(t)$ admit matrices
of this basis with at most one entry outside $\{0,1\}$ in total.
There are only finitely many choices of an exceptional position
and of the zeroes and ones elsewhere. Thus an infinite subfamily
is represented by one fixed pattern
\begin{equation}\label{eq:singlepattern}
 P_j(s)=C_j+sE,\qquad P_i(s)=C_i\quad(i\ne j),
\end{equation}
where the $C_i$ are $2n\times2n$ matrices with entries in $\{0,1\}$,
and $j$ is fixed. The $2n\times2n$ matrix $E$ has
one entry $1$ and all other entries zero; the corresponding
entry of $C_j$ is zero. The value $s$ varies with the module.
If all entries happen to lie in $\{0,1\}$, any position can be
designated, with $s$ equal to its value; hence these tuples are
also covered by the finitely many patterns.

Let $X,Y$ be commuting indeterminates. The arrow pencil obtained
from \eqref{eq:singlepattern} is
\begin{equation}\label{eq:pencil}
 X\sum_i a_iP_i(s)+Y\sum_i d_iP_i(s)
 =\sum_i(a_iX+d_iY)C_i+s(a_jX+d_jY)E.
\end{equation}
Fixing any $n$ rows and any $n$ columns, the resulting determinant
has the form
\begin{equation}\label{eq:affineminor}
 F_0(X,Y)+sF_1(X,Y).
\end{equation}
Indeed, the determinant expansion uses the entry in the position
of $E$ at most once. All other entries are independent of $s$.
Both $F_0$ and $F_1$ are homogeneous forms of degree $n$, with a
zero form allowed.

In the vertex-space basis of $R_n(t)$ the same pencil is
\[
 U_0(XI_n+YJ_n(t))V_0,
 \qquad
 U_0=\begin{pmatrix}0\\I_n\end{pmatrix},
 \quad V_0=\begin{pmatrix}I_n&0\end{pmatrix}.
\]
After an arbitrary change of basis on its entire $2n$-dimensional
space, it is
\begin{equation}\label{eq:factorpencil}
 U(XI_n+YJ_n(t))V,
 \qquad U=SU_0,\quad V=V_0S^{-1}
\end{equation}
for some $S\in\GL_{2n}(k)$. Both $U$ and $V$ have rank $n$.
For row and column sets $I_0,J_0$ of size $n$, let $U_{I_0}$
consist of those rows of $U$ and $V_{J_0}$ of those columns of
$V$. The corresponding minor of \eqref{eq:factorpencil} equals
\begin{equation}\label{eq:purepower}
 \det(U_{I_0})\det(V_{J_0})(X+tY)^n,
\end{equation}
because $XI_n+YJ_n(t)$ is upper triangular with diagonal
$X+tY$. The ranks of $U,V$ ensure that some choice has
$\det(U_{I_0})\det(V_{J_0})\ne0$.

There are only finitely many choices of $I_0,J_0$. One choice
therefore gives a nonzero minor for infinitely many parameters
$t$ in the fixed-pattern subfamily. For this choice, equations
\eqref{eq:affineminor} and \eqref{eq:purepower} imply that all
the corresponding forms $(X+tY)^n$ lie in the fixed vector space
$\operatorname{span}_k\{F_0,F_1\}$, of dimension at most two.

If $\operatorname{char}k\ne2$ and $n=2$, the coefficient vectors
of these forms in $X^2,XY,Y^2$ are $(1,2t,t^2)$. For three
distinct parameters $t_1,t_2,t_3$, their determinant is
\[
 2\prod_{1\le i<j\le3}(t_j-t_i)\ne0.
\]
If $\operatorname{char}k=2$ and $n=3$, the coefficient vectors
in $X^3,X^2Y,XY^2,Y^3$ are $(1,t,t^2,t^3)$. The determinant
of their first three coordinates is
$\prod_{i<j}(t_j-t_i)\ne0$.
Thus three distinct members are linearly independent in either
case, contradicting the two-dimensional span. This proves the
finiteness assertion for every $\mathcal B$.

The Kronecker algebra is tame by the classification of matrix
pencils; see \cite{Ringel1984}. By Lemma~\ref{lem:kroneckerfamily}
it has an infinite family of faithful indecomposables of the
fixed dimension $2n$. Applying the homogeneous-tube theorem as
in Proposition~\ref{prop:tube} gives a faithful homogeneous tube.
\end{proof}

In the standard vertex and arrow bases, the displayed modules
$R_n(t)$ have entries in $\{0,1,t\}$; the parameter $t$ occupies
the $n$ diagonal positions of the arrow matrix $J_n(t)$.
Theorem~\ref{thm:kronecker} concerns the total number of
exceptional positions, while Theorem~\ref{thm:main} rules out
even the repeated-value requirement \eqref{eq:alphabet}.

\endgroup

\clearpage
\part{Ringel's bound on the number of simple modules}
\begingroup
\StartPart{part3}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\el}{\operatorname{el}}
\newcommand{\modu}{\operatorname{mod}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\let\remark\unnumberedremark
\let\endremark\endunnumberedremark
\section{Introduction}

In his ICRA~IX lectures of 2000, published in 2002, Ringel asked
whether a minimal wild algebra can have more
than ten isomorphism classes of simple modules
\cite[Problem~2]{Ringel2002}. He expected a negative answer. The same
question appears as Problem~10.5 in Schr\"oer's FD-Atlas
\cite[\S10.2.1]{Schroer2023}.

The proposed bound is consistent with several classical
classifications. Ringel's discussion points to Unger's list of
concealed algebras arising from minimal wild hereditary algebras
\cite{Unger1990}. It also recalls the classification of local
representation types \cite{Ringel1975} and the work on algebras with
two simple modules. Br\"ustle and Han determined the representation
types of two-point algebras without loops and listed the minimal wild
algebras in that class \cite{BrustleHan2001}; Han subsequently treated
wild two-point algebras more generally \cite{Han2002}. These results
belong to the classical theory over algebraically closed fields.
For algebras with radical square zero over an algebraically closed
field, Han characterized strict wildness by the existence of a wild
hereditary factor algebra \cite{Han2001}. His list of minimal wild
algebras in this class has at most ten simple modules.

Over a general field, the scalar field in the source of a
representation embedding affects wildness. Simson explicitly
distinguished $k$-wildness from a convention permitting the source
field to be a finite extension of $k$
\cite[Definition~2.4 and the following remark]{Simson2003}.
We use the following convention. All algebras are associative and
unital. For a $k$-algebra $B$, the notation $\modu B$ means its category
of left modules that are finite-dimensional over $k$.
A \emph{representation embedding} is a faithful
exact $k$-linear functor that sends nonzero indecomposables to nonzero
indecomposables and reflects isomorphism classes. A finite-dimensional
$k$-algebra $A$ is \emph{$k$-wild} if there is a representation
embedding
\[
 \modu k\langle x,y\rangle\longrightarrow\modu A.
\]
It is \emph{strictly $k$-wild} if such a functor can be chosen fully
faithful. It is \emph{minimal $k$-wild} if it is $k$-wild and $A/I$
is not $k$-wild for every nonzero two-sided ideal $I$.

This is the wildness convention in \cite[\S2.2]{Schroer2023}.
The FD-Atlas assumes a commutative ground field in its general
conventions and uses factor-algebra minimality in Problem~10.5.
Ringel's later research proposal \cite[\S2.3]{Ringel2011} places the
ten-simple-module question in a discussion over an algebraically
closed field and then separately considers wildness for general
Artin algebras. The result below concerns the fixed-field formulation.
We write $s(A)$ for the number of isomorphism classes of simple
$A$-modules.

\begin{theorem}\label{thm:main}
Let $L/k$ be a finite cyclic Galois extension of degree $d>1$, and let
$\sigma$ generate $\Gal(L/k)$. For every even integer $n\ge4$, there
is an explicitly defined finite-dimensional $k$-algebra
$A_n(L/k,\sigma)$ with the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item It is connected, basic and hereditary, and
\[
 \dim_k A_n(L/k,\sigma)=d(2n+1),\qquad
 s\bigl(A_n(L/k,\sigma)\bigr)=n.
\]
Its center is $k$, its radical has square zero, and its semisimple
quotient is $L^n$.
\item It is strictly $k$-wild. The fully faithful exact embedding is
given by a bimodule free of rank $dn$ on the right over
$k\langle x,y\rangle$.
\item Every quotient by a nonzero two-sided ideal is not $k$-wild.
\end{enumerate}
\end{theorem}

\begin{remark}
Ringel discusses the ten-simple-module bound over an algebraically closed
field in his later research proposal \cite[\S2.3]{Ringel2011}.
Theorem~\ref{thm:main} requires a nontrivial finite cyclic Galois extension
of the ground field, so it leaves the algebraically closed case unresolved.
\end{remark}

\begin{corollary}\label{cor:fields}
The numbers of simple modules of minimal $k$-wild algebras are
unbounded for every field $k$ admitting a nontrivial finite cyclic
Galois extension. In particular:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every even $n\ge4$ there is a minimal $\R$-wild real
algebra of dimension $4n+2$ with $n$ simple modules;
\item for every prime power $q$ and every even $n\ge4$ there is a
minimal $\F_q$-wild algebra of dimension $4n+2$ with $n$ simple modules.
\end{enumerate}
In each case the algebras are hereditary and strictly wild over the
specified ground field. Taking $n=12$ gives $s(A)=12>10$.
\end{corollary}

The algebra is a species on an alternating cycle. Every vertex field
is $L$. One edge is doubled, one other edge has its right scalar
action twisted by $\sigma$, and the remaining edges have ordinary
scalar actions. The ordinary edges transmit a common matrix, and the
twisted edge forces its entries into $k$. The extra arrow then encodes
two arbitrary $k$-linear operators.

Each nonzero ideal contains
either an entire undoubled arrow block or a line in the doubled
block. Removing an undoubled block produces a central copy of $L$;
a separability argument rules out $k$-wildness. Removing a line in
the doubled block leaves a twisted cycle. After extending scalars to
$L$, this cycle is the path algebra of an acyclic Euclidean quiver
with $dn$ vertices. Generic modules give the descent needed to exclude
$k$-wildness of that quotient.

For $L/k=\C/\R$, the modules are systems of complex-linear and
conjugate-linear maps. Such systems have an established
classification theory. Duarte de Oliveira, Futorny, Klimchuk,
Kovalenko and Sergeichuk obtained canonical forms for cycles of
linear and semilinear maps \cite{Duarte2013}. Klimchuk, Kovalenko,
Rybalkina and Sergeichuk extended the finite and tame quiver
classifications to biquivers \cite{Klimchuk2016}. The construction
here combines a doubled cycle with a Galois twist and determines
the representation-embedding behavior of all its proper quotients.

Sections~\ref{sec:central} and~\ref{sec:generic} establish the two
non-wildness criteria. Section~\ref{sec:construction} defines the
algebras and computes their complete Hom spaces.
Section~\ref{sec:minimality} proves minimality. The last section
gives the real and finite-field forms and an explicit three-vertex
quotient after allowing a larger source field.

\section{A separable field in the center}\label{sec:central}

We first record an explicit finite source for later arguments. Let
$K_r$ denote the quiver with two vertices and $r$ arrows from the
first to the second.

\begin{lemma}\label{lem:finite-source}
For $r=2,3$ and every field $k$, there is a fully faithful exact
$k$-linear functor
\[
 \modu kK_r\longrightarrow\modu k\langle x,y\rangle.
\]
\end{lemma}
\begin{proof}
Put $S=kK_r$. Let $e$ be the idempotent of the first vertex and
let $a,b,c$ be the arrows, with $c=0$ when $r=2$. The elements
$1,e,a,b,c$ generate $S$. Write $E_{ij}$ for the matrix units in
$\Mat_3(S)$ and set
\[
 P=\begin{pmatrix}0&1&0\\0&0&1\\0&0&0\end{pmatrix},\qquad
 Q=\begin{pmatrix}0&e&a\\0&b&c\\1&0&0\end{pmatrix}.
\]
The algebra generated by $P,Q$ contains
\[
 P^2Q=E_{11},\qquad QE_{11}=E_{31},\qquad
 PE_{31}=E_{21},\qquad
 E_{11}P=E_{12},\qquad E_{11}P^2=E_{13}.
\]
Products $E_{i1}E_{1j}$ give all matrix units. Moreover,
\[
 E_{11}QE_{21}=eE_{11},\quad E_{11}QE_{31}=aE_{11},\quad
 E_{12}QE_{21}=bE_{11},\quad E_{12}QE_{31}=cE_{11}.
\]
These identities recover every matrix over $S$. Thus $P,Q$ generate
$\Mat_3(S)$ and define a surjection
$k\langle x,y\rangle\twoheadrightarrow\Mat_3(S)$.
The usual equivalence $M\mapsto M^3$ from left $S$-modules to left
$\Mat_3(S)$-modules, followed by restriction along this surjection,
has the required properties. In particular, restriction is fully
faithful because every matrix over $S$ is in the image.
\end{proof}

\begin{proposition}\label{prop:central}
Let $L/k$ be a nontrivial finite separable extension. If a
finite-dimensional $k$-algebra $B$ has a unital $k$-algebra embedding
$L\hookrightarrow Z(B)$, then $B$ is not $k$-wild.
\end{proposition}
\begin{proof}
We prove that there is no exact $k$-linear functor
\[
 F:\modu S\longrightarrow\modu B,\qquad S=kK_2,
\]
that preserves nonzero indecomposables. This suffices by
Lemma~\ref{lem:finite-source}.

Suppose that such a functor exists. Let $T=F(S)$, with its right
$S$-action obtained by applying $F$ to the right-multiplication
endomorphisms of the left regular module $S$. Finite free
presentations give a natural isomorphism
\begin{equation}\label{eq:watts}
 F(N)\simeq T\otimes_S N\qquad(N\in\modu S).
\end{equation}
Indeed, this isomorphism holds on finite free modules by additivity,
and both functors carry a presentation $S^u\to S^v\to N\to0$ to
its corresponding cokernel. It is independent of the presentation
and natural by lifting maps to free presentations. Exactness makes
$T_S$ flat, and hence projective: exactness extends from finite
modules to arbitrary modules by filtered colimits, while $T_S$ is
finitely presented.

The central $L$-action commutes with the right $S$-action. It makes
$T$ a right module over $R=L\otimes_k S$ by
$t(\lambda\otimes s)=\lambda ts$. This right $R$-module is
projective. To see this, choose a primitive element $\alpha$
for $L/k$, let $f$ be its minimal polynomial, and put
$g(t)=f(t)/(t-\alpha)\in L[t]$. Under
$L\otimes_k L\simeq L[t]/(f(t))$, where $1\otimes\alpha$
corresponds to $t$, the class of $g(t)/f'(\alpha)$ gives an element
\[
 \sum_j u_j\otimes v_j\in L\otimes_k L,
 \qquad \sum_j u_jv_j=1.
\]
The multiplication map is evaluation at $t=\alpha$, and
$g(\alpha)=f'(\alpha)\ne0$. Also $(t-\alpha)g(t)=f(t)$,
so multiplication by $\alpha\otimes1$ and by $1\otimes\alpha$
agrees on this element. Since $L=k[\alpha]$, it follows that
\[
 \sum_j\lambda u_j\otimes v_j
 =\sum_j u_j\otimes v_j\lambda\qquad(\lambda\in L).
\]
For an epimorphism $p:U\to T$ of right $R$-modules, choose an
$S$-linear section $s:T\to U$. The map
\[
 s_R(t)=\sum_j s(tu_j)v_j
\]
is $S$-linear. The separability identity gives
$s_R(t\lambda)=s_R(t)\lambda$, and
$ps_R(t)=t\sum_j u_jv_j=t$. It is therefore an $R$-linear
section of $p$.

Let $e_1,e_2$ denote the vertex idempotents in $S$ and their
images in $R=LK_2$.
Its finitely generated projective right modules are direct sums
of the two vertex projectives. Thus
\begin{equation}\label{eq:central-projective}
 T_R\simeq(e_1R)^{m_1}\oplus(e_2R)^{m_2}
\end{equation}
for some nonnegative integers $m_1,m_2$. Consider the $S$-module
\[
 N=(L,L;1,\alpha),
\]
where the second arrow is multiplication by $\alpha$.
An endomorphism has equal components because of the first arrow;
the second says that the common $k$-linear map commutes with
$k[\alpha]=L$. Consequently $\End_S(N)=L$ and $N$ is
indecomposable.

There are two commuting actions of $L$ on $F(N)$ by
$B$-endomorphisms: one comes from $L\subseteq Z(B)$, and the
other from $F(\End_S(N))$. Tensoring
\eqref{eq:central-projective} with $N$ shows that, as a module for
these two actions,
\begin{equation}\label{eq:two-fields}
 F(N)\simeq(L\otimes_k L)^{m_1+m_2}.
\end{equation}
Here $e_1N=e_2N=L$. The isomorphism
\eqref{eq:central-projective} preserves the first action because it
is $R$-linear, and tensoring preserves the second action. This
justifies \eqref{eq:two-fields} as a statement about both actions.
The exponent is positive since $F(N)\ne0$.

The ring $L\otimes_k L$ has a nontrivial idempotent. In fact,
\[
 L\otimes_k L\simeq L[t]/(f(t))
 \simeq L\times L[t]/(g(t)).
\]
The factors are relatively prime because $f'(\alpha)\ne0$, and
the second factor is nonzero because $[L:k]>1$.
By \eqref{eq:two-fields}, the action of $L\otimes_k L$ on
$F(N)$ is faithful. Its nontrivial idempotent therefore acts as a
nontrivial idempotent $B$-endomorphism of $F(N)$. This decomposes
$F(N)$, contradicting the choice of $F$.
\end{proof}

\section{Generic modules and finite descent}\label{sec:generic}

For a module $M$ over a finite-dimensional $k$-algebra $B$, let
$\el_B(M)$ be its length over $\End_B(M)$ acting by evaluation.
The module is \emph{endofinite} if this length is finite. It is
\emph{generic} if it is indecomposable, endofinite and
infinite-dimensional over $k$. The algebra $B$ is
\emph{generically tame} if it has only finitely many isomorphism
classes of generic modules of each fixed endolength.

We use the following standard structure facts for endofinite
modules \cite[\S\S4--6]{CrawleyBoevey1992}; see also
\cite[Propositions~13.2.1--13.2.2]{Krause2022} and
\cite[Lemma~2.1 and Proposition~2.2]{Perez2016}:
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item Every endofinite module is pure-injective.
\item Every endofinite module is a direct sum of copies of finitely
many indecomposable endofinite modules. An indecomposable summand
has endolength at most that of the original module.
\item If an indecomposable endofinite module is a direct summand
of $\bigoplus_{i\in I}M_i$, it is a direct summand of some $M_i$.
\end{enumerate}
These facts hold for arbitrary rings. In (E2), the multiplicities
may be infinite. A monomorphism is pure if it remains a monomorphism
after tensoring with any right module. A module is pure-injective
if every pure monomorphism with that module as domain splits.

\begin{lemma}\label{lem:generic-embedding}
Let $S,B$ be finite-dimensional $k$-algebras. If there is a
representation embedding $F:\modu S\to\modu B$ and $B$ is
generically tame, then $S$ is generically tame.
\end{lemma}
\begin{proof}
As in \eqref{eq:watts}, write $F=T\otimes_S-$, where
${}_BT_S$ is finite-dimensional and $T_S$ is projective. We use
the same formula to extend $F$ to all modules. Its right adjoint is
\[
 I=\Hom_B(T,-),\qquad
 (sf)(t)=f(ts)\quad(s\in S).
\]
Let $\eta_M:M\to IFM$ be the adjunction unit.

We first prove that $\eta_N$ splits for every finite-dimensional
$S$-module $N$. The functor $F$ preserves radical morphisms
between finite-dimensional modules. For nonisomorphic
indecomposables this follows because their images are nonisomorphic
indecomposables. For an endomorphism of an indecomposable, a radical
element is nilpotent and its image remains nilpotent. The assertion
for arbitrary finite direct sums follows by writing the morphisms
in indecomposable blocks.

It is enough to consider indecomposable $N$.
The triangle identity makes $F\eta_N$ a split monomorphism.
Since $F$ is faithful and exact on finite modules, it reflects
monomorphisms, so $\eta_N$ is a monomorphism. If $N$ is
injective, this monomorphism splits. Otherwise
there is a left almost split morphism $a:N\to E$ in $\modu S$
\cite[Chapter~V]{ARS1995}. If $\eta_N$ did not split, the
defining property of $a$ would give $\eta_N=ha$ for a map
$h:E\to IFN$. With $\varepsilon$ denoting the counit, the
triangle identity would then give
\[
 1_{FN}=\varepsilon_{FN}F(\eta_N)
       =\varepsilon_{FN}F(h)F(a).
\]
Thus $F(a)$ would be a split monomorphism. This is impossible:
$a$ is radical, $F$ preserves radical morphisms, and a radical
morphism with nonzero domain cannot have a left inverse. Finite
direct sums now prove the assertion for every $N$.

The left $B$-module $T$ is finitely presented, so $I$ commutes
with filtered colimits. Every $S$-module is the filtered union of
its finite-dimensional submodules. Naturality therefore expresses
$\eta_M$ as a filtered colimit of split monomorphisms. Such a
colimit is pure: tensoring preserves the filtered colimit and each
of the split monomorphisms. By (E1), for every endofinite $G$ we
obtain
\begin{equation}\label{eq:generic-summand}
 G\text{ is a direct summand of }IFG.
\end{equation}

Choose $q$ generators of $T_S$ and $p$ generators of ${}_BT$.
For an endofinite $S$-module $M$, tensoring a surjection
$S^q\to T$ gives a surjection $M^q\to FM$ compatible with
the action of $\End_S(M)$. The image of this endomorphism ring
lies in $\End_B(FM)$. Enlarging an acting ring can only reduce
module length. Hence
\begin{equation}\label{eq:endo-bounds}
 \el_B(FM)\le q\el_S(M).
\end{equation}
Likewise, evaluation on the $p$ chosen generators embeds
$IH$ into $H^p$, compatibly with $\End_B(H)$, and gives
\begin{equation}\label{eq:hom-bound}
 \el_S(IH)\le p\el_B(H)
\end{equation}
for every endofinite $B$-module $H$.

Fix a positive integer $e$ and a generic $S$-module $G$ with
$\el_S(G)=e$. By (E2) and \eqref{eq:endo-bounds},
\[
 FG\simeq\bigoplus_{j=1}^t H_j^{(\kappa_j)},\qquad
 \el_B(H_j)\le qe,
\]
where the $H_j$ are indecomposable endofinite modules and the
$\kappa_j$ are nonzero cardinals. The functor $I$ commutes with
direct sums because $T$ is finitely generated. Apply (E3) to
\eqref{eq:generic-summand}: $G$ is a summand of $IH_j$ for
some $j$. This $H_j$ is infinite-dimensional, since otherwise
$IH_j$ would be finite-dimensional. It is therefore generic.

Generic tameness of $B$ leaves only finitely many possible
isomorphism classes of generic $H_j$ with endolength at most
$qe$. For each of these, \eqref{eq:hom-bound} and (E2)--(E3)
give only finitely many indecomposable summand types of $IH_j$.
Every $G$ of endolength $e$ is among these types. This proves
generic tameness of $S$.
\end{proof}

\begin{corollary}\label{cor:generic-nonwild}
A generically tame finite-dimensional $k$-algebra is not $k$-wild.
\end{corollary}
\begin{proof}
The algebra $S=kK_3$ is not generically tame. Set $K=k(t)$,
where $t$ is transcendental over $k$, and, for each integer
$m\ge2$, consider
\[
 G_m=(K,K;1,t,t^m).
\]
A homomorphism $G_m\to G_l$ has equal components because of
the first arrow. The second arrow forces the common $k$-linear
map to commute with multiplication by $t$, hence with all
polynomials and their inverses in $K$. It is multiplication by
some $c\in K$. The last arrow imposes
$c(t^m-t^l)=0$. Thus
\[
 \End_S(G_m)=K,\qquad
 \Hom_S(G_m,G_l)=0\quad(m\ne l).
\]
The modules $G_m$ are pairwise nonisomorphic generics of
endolength two. If a generically tame algebra were $k$-wild,
Lemma~\ref{lem:finite-source} would give a representation embedding
from $\modu S$ into its module category, contrary to
Lemma~\ref{lem:generic-embedding}.
\end{proof}

\begin{lemma}\label{lem:finite-descent}
Let $E/k$ be a finite field extension and $B$ a finite-dimensional
$k$-algebra. If $B_E=B\otimes_k E$ is generically tame over $E$,
then $B$ is generically tame over $k$.
\end{lemma}
\begin{proof}
Write $r=[E:k]$. For an endofinite $B$-module $M$, the action
of $\End_B(M)$ on $M_E=M\otimes_k E$ gives
\[
 \el_{B_E}(M_E)\le r\el_B(M).
\]
Indeed, choosing a $k$-basis of $E$ identifies $M_E$ with
$M^r$ as a module over $\End_B(M)$, and this acting ring is
contained in $\End_{B_E}(M_E)$. For a $B_E$-module $H$,
restriction of scalars gives
\[
 \el_B(\Res H)\le\el_{B_E}(H),
\]
because every $B_E$-endomorphism is a $B$-endomorphism.

Choose a $k$-linear map $\lambda:E\to k$ with
$\lambda(1)=1$. The maps $m\mapsto m\otimes1$ and
$m\otimes z\mapsto\lambda(z)m$ exhibit $M$ as a direct
summand of $\Res M_E$.

Fix a generic $B$-module $G$ of endolength $e$. Apply (E2) to
$G_E$. Its indecomposable summands have endolength at most $re$.
Restriction commutes with direct sums, and (E3) shows that $G$
is a summand of $\Res H$ for one such indecomposable summand
$H$. This $H$ is generic over $E$, since a finite-dimensional
$E$-module remains finite-dimensional over $k$.
There are only finitely many possible generic $H$ of endolength
at most $re$. Each $\Res H$ is endofinite, so (E2)--(E3)
give finitely many possible indecomposable summand types.
This proves the required finiteness for $G$.
\end{proof}

We also use the classical fact that the path algebra of a connected
acyclic Euclidean quiver over any field has a unique generic module
up to isomorphism. This is part of the theory of infinite-dimensional
representations of tame hereditary algebras
\cite{Ringel1979}; the statement with an arbitrary ground field is
recalled explicitly in \cite[p.~9727]{Ringel2015}. In particular,
these path algebras are generically tame. Together with the two
preceding results, it gives the following criterion.

\begin{corollary}\label{cor:euclidean-descent}
Let $B$ be a finite-dimensional $k$-algebra and $E/k$ a finite
extension. If $B\otimes_k E$ is the path
algebra of a connected acyclic Euclidean quiver over $E$, then
$B$ is not $k$-wild.
\end{corollary}

\section{The algebra and its representation embedding}\label{sec:construction}

Fix a finite cyclic Galois extension $L/k$ of degree $d>1$, a generator
$\sigma$ of its Galois group, and an even integer $n\ge4$.
Take vertices $1,\ldots,n$ and orient every edge of the cycle
\[
 \{1,2\},\{2,3\},\ldots,\{n-1,n\},\{n,1\}
\]
from its odd endpoint to its even endpoint. Write $a_i$ for
the arrow on $\{i,i+1\}$, for $1\le i<n$, and write
$\kappa:1\to n$ for the remaining arrow. Add a second arrow
$b:1\to2$, parallel to $a_1$.

Let
\[
 D=\prod_{i=1}^n Le_i,
 \qquad
 J=\left(\bigoplus_{i=1}^{n-1}La_i\right)\oplus Lb\oplus L\kappa.
\]
Here $e_i$ are the coordinate idempotents of $D$.
For an ordinary arrow $a:s\to t$, its summand is in $e_tJe_s$
and has the usual left and right $L$-actions. On $L\kappa$,
the left action is ordinary and the right action is
\begin{equation}\label{eq:twist}
 (u\kappa)\lambda=u\sigma(\lambda)\kappa
 \qquad(u,\lambda\in L).
\end{equation}
All other vertex actions on a given summand are zero. Define
\begin{equation}\label{eq:algebra}
 A_n(L/k,\sigma)=D\oplus J,\qquad
 (z,u)(z',u')=(zz',zu'+uz').
\end{equation}
The bimodule axioms make this multiplication associative, with
identity $\sum_i e_i$. In the rest of the proof write $A$ for
this algebra.

\begin{lemma}\label{lem:structure}
The algebra $A$ has the properties in Theorem~\ref{thm:main}\textup{(i)}.
\end{lemma}
\begin{proof}
The ideal $J$ has square zero and $A/J=D$ is semisimple, so
$J=\rad A$. There are $n$ vertex summands and $n+1$ arrow
summands, each of $k$-dimension $d$. Therefore
\[
 \dim_k A=dn+d(n+1)=d(2n+1).
\]
The quotient $D=L^n$ shows that $A$ is basic and has exactly
$n$ simple modules. Each has $k$-dimension $d$.

A central element commutes with every $e_i$, so it has no
off-diagonal arrow component and lies in $D$. Write it as
$\sum_i z_i e_i$. Every ordinary arrow gives $z_t=z_s$.
The arrows $a_1,\ldots,a_{n-1}$ form a spanning tree, so
all $z_i$ equal an element $z\in L$. Equation~\eqref{eq:twist}
then gives $z=\sigma(z)$. Hence $Z(A)=k$. In particular,
$A$ has no nontrivial central idempotent and is connected.

Every arrow ends at an even vertex and starts at an odd vertex.
Thus $J\otimes_DJ=0$. For any left $A$-module $M$, consider
\begin{equation}\label{eq:hereditary}
 0\longrightarrow A\otimes_DJ\otimes_DM
 \xrightarrow{\delta}A\otimes_DM
 \xrightarrow{\mu}M\longrightarrow0,
\end{equation}
where
\[
 \delta(a\otimes u\otimes m)=au\otimes m-a\otimes um,
 \qquad \mu(a\otimes m)=am.
\]
These maps are $A$-linear. As $D$-modules, the first nonzero
term is $J\otimes_DM$ and the next is
$M\oplus(J\otimes_DM)$. If $\rho:J\otimes_DM\to M$
is the action map, then
\[
 \delta(v)=(-\rho(v),v),\qquad
 \mu(m,v)=m+\rho(v).
\]
This proves exactness of \eqref{eq:hereditary}. Both induced
modules are projective because $D$ is semisimple. Every $M$
therefore has projective dimension at most one, proving that
$A$ is hereditary.
\end{proof}

\begin{proposition}\label{prop:embedding}
The algebra $A$ is strictly $k$-wild, with the right free rank
asserted in Theorem~\ref{thm:main}\textup{(ii)}.
\end{proposition}
\begin{proof}
Choose $\alpha\in L\setminus k$. A finite-dimensional
$k\langle x,y\rangle$-module is a vector space $V$ equipped
with two $k$-linear endomorphisms $X,Y$. Put $L\otimes_kV$
at every vertex. Assign the following operators to the arrows:
\begin{align}
 a_i &: 1_{L\otimes V} &&(1\le i<n),\notag\\
 \kappa &: \sigma\otimes1_V,\label{eq:functor}\\
 b &: 1_L\otimes X+\alpha\otimes Y.\notag
\end{align}
Here $(\alpha\otimes Y)(z\otimes v)=\alpha z\otimes Yv$.
The first and last maps are $L$-linear. The middle map obeys
$\kappa(\lambda w)=\sigma(\lambda)\kappa(w)$, exactly
the module relation prescribed by \eqref{eq:twist}.
There are no composable arrows, so these data define an
$A$-module $F(V)$.

Let $(W,X',Y')$ be a second source module and let
$H:F(V)\to F(W)$ be any $A$-homomorphism. The vertex
idempotents and the vertex fields make its components
$H_i:L\otimes V\to L\otimes W$ $L$-linear. The identity
arrows force all $H_i$ to be one common map, say $H_0$.
The twisted-arrow equation is
\[
 H_0(\sigma\otimes1_V)=(\sigma\otimes1_W)H_0.
\]
In any $k$-bases of $V,W$, the entries of the matrix of $H_0$
are fixed by $\sigma$. They therefore belong to $k$.
Consequently $H_0=1_L\otimes h$ for a unique $k$-linear
map $h:V\to W$. The last arrow gives
\[
 1_L\otimes(hX-X'h)+\alpha\otimes(hY-Y'h)=0.
\]
Since $1,\alpha$ are linearly independent over $k$, this is
equivalent to $hX=X'h$ and $hY=Y'h$. Conversely, any such
$h$ satisfies all arrow equations. We have proved the natural
isomorphism
\begin{equation}\label{eq:full-hom}
 \Hom_A(F(V),F(W))\simeq
 \Hom_{k\langle x,y\rangle}(V,W).
\end{equation}
It respects composition and identities. The functor is exact
because its value at each vertex is extension of scalars
$L\otimes_k-$. Thus it is fully faithful and exact. The induced
isomorphisms of endomorphism rings preserve indecomposability,
and full faithfulness reflects isomorphisms.

For the bimodule realization, set $B=k\langle x,y\rangle$
and take $T_i=L\otimes_k B$ at each vertex as a right
$B$-module. The ordinary arrows act identically, $\kappa$
acts by $\sigma\otimes1_B$, and $b$ acts by
\[
 z\otimes u\longmapsto z\otimes xu+\alpha z\otimes yu.
\]
All these operators are right $B$-linear. They define an
$A$--$B$-bimodule $T=\bigoplus_i T_i$, free of right rank
$dn$. The functor $T\otimes_B-$ is the functor just
constructed. In particular, \eqref{eq:full-hom} proves the
claimed strict wildness.
\end{proof}

\section{All proper factor algebras}\label{sec:minimality}

The ordinary double-arrow block is
$e_2Je_1=La_1\oplus Lb$. Every other nonzero arrow block
has left $L$-dimension one. We call these latter blocks
\emph{undoubled}.

\begin{lemma}\label{lem:ideals}
Every nonzero two-sided ideal $I$ of $A$ contains either
an undoubled arrow block or an $L$-line in
$La_1\oplus Lb$.
\end{lemma}
\begin{proof}
The idempotents give
$I=\bigoplus_{i,j}e_iIe_j$. If $e_iIe_i\ne0$ for some
$i$, then $e_iIe_i=Le_i$, since $e_iAe_i=L$ is a field.
Thus $e_i\in I$. Every vertex is incident to an undoubled
edge when $n\ge4$, and multiplying that block by $e_i$
puts the whole block in $I$.

Otherwise all diagonal components vanish and $I\subseteq J$.
Choose a nonzero component $e_tIe_s$. If its arrow block is
undoubled, its one-dimensional left $L$-space has no nonzero
proper left $L$-subspace. The entire block lies in $I$.
The remaining possibility is a nonzero subspace of
$La_1\oplus Lb$, and it contains an $L$-line. Each block
and each such line is itself a two-sided ideal, since it is a
$D$-subbimodule of $J$ and $J^2=0$.
\end{proof}

\begin{lemma}\label{lem:cut-edge}
If $U$ is an undoubled arrow block, then $A/U$ has a unital
central copy of $L$. In particular, $A/U$ is not $k$-wild.
\end{lemma}
\begin{proof}
Deleting that edge breaks the original $n$-cycle. Its remaining
edges form a tree; the second arrow at $\{1,2\}$ is parallel
to an ordinary edge of that tree. For a surviving arrow $a$,
write $s(a)$ and $t(a)$ for its source and target. Put
$\tau_a=1$ if it is ordinary and
$\tau_\kappa=\sigma$ if it is the twisted arrow.
Choose one vertex and an automorphism $\theta_i$ of $L/k$
there. Propagate along the tree by requiring
\[
 \theta_{t(a)}=\tau_a\theta_{s(a)}.
\]
When traversing an arrow backwards, use $\tau_a^{-1}$.
A tree has a unique path between vertices, so this defines
every $\theta_i$ consistently. The parallel ordinary arrow
imposes the same equation as its tree edge. Therefore
\[
 L\longrightarrow A/U,\qquad
 z\longmapsto\sum_{i=1}^n\theta_i(z)e_i
\]
is a unital injective $k$-algebra map. Its values commute with
all vertex fields. On an arrow block the equation above says
that left and right multiplication by its value agree; hence
its image is central. Proposition~\ref{prop:central} applies.
\end{proof}

Let $C_n(L/k,\sigma)$ be the algebra obtained from $A$ by
deleting the arrow $b$, so it has one arrow on each edge of
the twisted cycle.

\begin{lemma}\label{lem:split-cycle}
There is an isomorphism of $L$-algebras
\[
 C_n(L/k,\sigma)\otimes_k L\simeq LQ,
\]
where $Q$ is a connected acyclic quiver whose underlying graph
is a cycle with $dn$ vertices.
\end{lemma}
\begin{proof}
The Galois isomorphism
\begin{equation}\label{eq:galois-split}
 L\otimes_k L\longrightarrow\prod_{r\in\mathbb Z/d\mathbb Z}L,
 \qquad u\otimes v\longmapsto(\sigma^r(u)v)_r
\end{equation}
splits every vertex into vertices $(i,r)$. Every ordinary
arrow splits into one arrow between the corresponding vertices
with equal labels $r$. For the twisted block, its component at
target label $r$ has right action
\[
 \sigma^r\bigl(u\sigma(\lambda)\bigr)v
 =\sigma^r(u)v\,\sigma^{r+1}(\lambda).
\]
It therefore joins $(1,r+1)$ to $(n,r)$.

For each $r$, the ordinary arrows form the path through
$(1,r),(2,r),\ldots,(n,r)$. The last edge connects
$(n,r)$ to $(1,r+1)$. Following these paths visits all
$d$ labels before returning, because addition by one generates
$\mathbb Z/d\mathbb Z$. The resulting graph is one cycle of
length $dn$.

All arrows still go from an odd first coordinate to an even
first coordinate. Thus no two arrows are composable. Each
vertex and arrow block is one-dimensional over the new scalar
field $L$. The split algebra consequently has precisely the
idempotents, arrows and multiplication of the path algebra
$LQ$, giving the asserted isomorphism. The quiver is acyclic
and of type $\widetilde A_{dn-1}$.
\end{proof}

\begin{lemma}\label{lem:cut-line}
For every $L$-line $U\subseteq La_1\oplus Lb$, the quotient
$A/U$ is not $k$-wild.
\end{lemma}
\begin{proof}
Every element of $\GL_2(L)$ acting on $La_1\oplus Lb$,
and as the identity elsewhere, is an automorphism of $A$.
Indeed, the left and right actions on this block are the
ordinary scalar actions, and all products within $J$ vanish.
The group is transitive on its $L$-lines. Hence every such
quotient is isomorphic to $C_n(L/k,\sigma)$.
By Lemma~\ref{lem:split-cycle} and
Corollary~\ref{cor:euclidean-descent}, this algebra is not
$k$-wild.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:structure} proves part~(i), and
Proposition~\ref{prop:embedding} proves part~(ii).
Let $I\ne0$ be any two-sided ideal. If $I=A$, the quotient
is zero and is not wild. Otherwise Lemma~\ref{lem:ideals}
supplies an ideal $U\subseteq I$ of one of the two stated
types. Lemmas~\ref{lem:cut-edge} and~\ref{lem:cut-line} show
that $A/U$ is not $k$-wild. Inflation along
$A/U\twoheadrightarrow A/I$ is fully faithful and exact.
If $A/I$ were $k$-wild, composing its representation embedding
with inflation would make $A/U$ $k$-wild. This contradiction
proves part~(iii).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fields}]
Apply Theorem~\ref{thm:main} to $\C/\R$ with complex
conjugation, and to $\F_{q^2}/\F_q$ with the Frobenius
automorphism $z\mapsto z^q$. Both extensions are cyclic
of degree two. The formula $d(2n+1)$ becomes $4n+2$.
Even integers $n$ are unbounded, and $n=12$ gives dimension
$50$ and twelve simple modules.
\end{proof}

\section{Examples and the source field}\label{sec:examples}

\subsection{The real algebra}
For $L/k=\C/\R$, take $\alpha=i$. At each vertex the
embedding bimodule is $B^2$, where $B=\R\langle x,y\rangle$.
In the real basis $(1,i)$, multiplication by $i$, the twisted
arrow and the extra arrow are respectively
\[
 \begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 \begin{pmatrix}x&-y\\y&x\end{pmatrix}.
\]
Every ordinary tree arrow is the $2\times2$ identity.
These formulas specify the right-free bimodule of rank $2n$
entirely over $\R$. The algebra itself has $n$ vertex copies
of $\C$ and $n+1$ arrow copies, so the example with $n=12$
has real dimension $50$. Its twelve simple modules have real
dimension two.

In this case Proposition~\ref{prop:central} also has a direct
proof. Regard the quaternions $\mathbb H$ as a simple
$\R\langle x,y\rangle$-module, with $x,y$ acting by left
multiplication by the quaternion units $\mathbf i,\mathbf j$.
These units generate $\mathbb H$. The right multiplication
endomorphisms $U_0,V_0$ satisfy
\[
 U_0^2=V_0^2=-1,\qquad U_0V_0=-V_0U_0.
\]
For a representation embedding into modules over an algebra
with central $\C$, their images $U,V$ satisfy the same
relations. Central multiplication by $i$ is an endomorphism
$Z$ commuting with both. Thus
\[
 e=\frac{1+ZU}{2},\qquad e^2=e.
\]
If $e$ were $0$ or $1$, then $U$ would equal $Z$ or $-Z$.
It would commute with $V$, contradicting anticommutation and
invertibility. Therefore $e$ is a nontrivial idempotent in
the endomorphism ring of the image of the simple module
$\mathbb H$, contradicting indecomposability.

\subsection{Finite fields}
For every prime power $q$, choose
$\alpha\in\F_{q^2}\setminus\F_q$ and use
$\sigma(z)=z^q$. Formula~\eqref{eq:functor} becomes
\[
 a_i=1,\qquad
 \kappa(z\otimes v)=z^q\otimes v,\qquad
 b=1\otimes X+\alpha\otimes Y.
\]
The equalizer of the Frobenius action on the entries of a
matrix is exactly $\F_q$. Thus the complete Hom computation
works in every characteristic. The central-field argument
uses separability, and the single-cycle quotient splits over
$\F_{q^2}$ into a $2n$-cycle. This gives the same explicit
dimension $4n+2$ in characteristic two as well.

\subsection{A three-vertex quotient}
The construction also displays the effect of enlarging the source
field in the definition of wildness.

\begin{proposition}\label{prop:three-vertices}
The quotient of $A_n(L/k,\sigma)$ supported on vertices
$1,2,3$ is the $L$-path algebra of
\[
 1\mathrel{\substack{\longrightarrow\\[-4pt]\longrightarrow}}2
 \longleftarrow3.
\]
It admits a fully faithful exact $L$-linear embedding from
$\modu L\langle x,y\rangle$.
\end{proposition}
\begin{proof}
Take the quotient by the ideal generated by
$e_4,\ldots,e_n$. It retains the two ordinary arrows
$a_1,b:1\to2$ and the ordinary arrow $a_2:3\to2$.
All vertex fields are $L$, with ordinary scalar actions,
which proves the path-algebra description.

For an $L\langle x,y\rangle$-module $(V,X,Y)$, put
$V\oplus V$ at vertices $1,2$, put $V$ at vertex $3$,
and assign the three arrows the maps
\[
 I_{V\oplus V},\qquad
 \begin{pmatrix}X&Y\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}1\\0\end{pmatrix},
\]
respectively. Let $(W,X',Y')$ be a second source module and
write $H_i$ for the components of a homomorphism between the
associated representations. The identity arrow gives a common
component $H$ at vertices $1,2$. The last arrow forces
\[
 H=\begin{pmatrix}P&Q\\0&R\end{pmatrix},
 \qquad H_3=P.
\]
The remaining equation is
\[
 \begin{pmatrix}PX+Q&PY\\R&0\end{pmatrix}
 =\begin{pmatrix}X'P&X'Q+Y'R\\P&Q\end{pmatrix}.
\]
It gives $Q=0$, $R=P$, $PX=X'P$ and $PY=Y'P$.
Thus all homomorphisms are precisely the source-module
homomorphisms. The construction is exact at every vertex,
proving the assertion.
\end{proof}

Consequently, in the convention permitting a finite extension
of the source field, each algebra in Theorem~\ref{thm:main}
already has a wild proper quotient on three vertices. Under the
fixed-field convention, this quotient has central field $L$,
and Proposition~\ref{prop:central} applies.

\endgroup

\clearpage
\part{Schr\"oer's generic tameness conjecture}
\begingroup
\StartPart{part4}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\el}{\operatorname{el}}
\newcommand{\modu}{\operatorname{mod}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathbb H}
\section{Introduction}

The tame--wild dichotomy concerns the classification of finite-dimensional modules over a finite-dimensional algebra. Over an algebraically closed field, Drozd's theorem gives two mutually exclusive possibilities: tame representation type and wild representation type \cite{Drozd80}. Crawley-Boevey gives a proof using bocses \cite{CB88}. Wildness is expressed by a representation embedding from the module category of a free algebra in two generators.

Crawley-Boevey developed the theory of generic modules to study representation type through infinite-dimensional modules with finite endolength \cite{CB91,CB92}. The endolength of a module is its composition length under the action of its full endomorphism ring. A generic module is indecomposable, has infinite ordinary module length, and has finite endolength. An algebra is generically tame when each fixed endolength occurs for only finitely many generic modules up to isomorphism. For finite-dimensional algebras over an algebraically closed field, Crawley-Boevey proved that tameness and generic tameness are equivalent \cite{CB91}.

Over a general field, the field used in a representation embedding matters. One convention keeps the source equal to the free algebra over the given ground field. Another allows a finite extension of that field in the source. Simson explicitly distinguishes these conventions in \cite[Definition~2.4 and the remark on p.~98 preceding Lemma~2.5]{Simson03}. Arnold and Simson discuss the same distinction for module categories in \cite[\S2, p.~3]{AS05}, as does Simson in \cite[\S2]{Simson05}. Crawley-Boevey's characterization of strict wildness in \cite[\S8.2]{CB92} also uses a finite source-field extension.

In \cite[\S7.2]{CB92}, Crawley-Boevey calls an algebra generically wild if some generic module has an endomorphism ring satisfying no polynomial identity. His conjecture in \cite[\S7.4]{CB92} concerns the dichotomy between generic tameness and this form of generic wildness for algebras finite as modules over their Noetherian centers. The hereditary case in \cite[\S8.4]{CB92} already supplies non-generically-tame examples over arbitrary fields. The fixed-field obstruction below concerns the choice of source field in a representation embedding.

Generic tameness has also been studied using parameter rings and scalar extension. Kasjan proves that generic tameness is preserved and reflected under finite separable base-field extension, and that extension to an algebraic closure preserves generic tameness over an infinite perfect field \cite{Kasjan01}. Bautista, P\'erez and Salmer\'on parametrize almost all indecomposable modules of each fixed finite dimension over a generically tame algebra over an infinite perfect field, using bounded principal ideal domains \cite{BPS12}. For generically tame algebras over real closed fields, they describe the relation between finite-dimensional families and generic modules \cite{BPS14}. P\'erez proves that, over a perfect field, semigeneric tameness is equivalent to tameness after extension to an algebraic closure \cite[Theorem~1.8]{Perez16}. Central generic tameness and its relation with almost-sharp wildness are treated in \cite{BPS16}.

Bautista, P\'erez and Salmer\'on also construct representation embeddings from bounded principal ideal domains for algebras of infinite representation type over perfect fields \cite{BPS25}. In the wild cases, their construction retains a finite extension of the source field; see the proofs of Lemma~5.5 and Lemma~5.6, Case~1, in their arXiv version~2.

For a finite-dimensional algebra $A$ over an arbitrary field $k$, Conjecture~2.7 of the December~29, 2023 version of Schr\"oer's \emph{Atlas of Finite-Dimensional Algebras} \cite[pp.~39, 41]{Atlas} asserts the equivalence
\begin{equation}\label{eq:conjecture}
 A\text{ is not wild}
 \quad\Longleftrightarrow\quad
 A\text{ is generically tame}.
\end{equation}
Section~2.2 of the same source defines wildness by an embedding with the source field fixed. We use that definition throughout, writing \emph{$k$-wild} to display the field explicitly.

All algebras are associative and unital, and all modules are unital left modules unless a right action is specified. For a $k$-algebra $A$, let $Z(A)$ denote its center, let $\modu A$ denote the category of left $A$-modules finite-dimensional over $k$, and let $\Mod A$ denote the category of all left $A$-modules. Write $\Hom_A(M,N)$ for the space of $A$-linear maps and $\End_A(M)=\Hom_A(M,M)$. The algebra $A$ is \emph{$k$-wild} if there is a faithful exact $k$-linear functor
\begin{equation}\label{eq:wildfunctor}
 F:\modu k\langle u,v\rangle\longrightarrow\modu A
\end{equation}
such that $F(M)$ is nonzero and indecomposable whenever $M$ is nonzero and indecomposable, and $F(M)\cong F(N)$ implies $M\cong N$. We call a functor satisfying these conditions a representation embedding. For $M\in\Mod A$, put
\[
 \el_A(M)=\operatorname{length}_{\End_A(M)}M,
\]
where $\End_A(M)$ acts on the left by evaluation, with multiplication given by composition.

For a positive integer $r$, let $Q_r$ be the quiver with vertices $1,2$ and $r$ arrows from $1$ to $2$. For a finite extension $L/k$, consider the following $k$-algebras, obtained by restricting scalars:
\begin{equation}\label{eq:algebras}
 \Lambda_L=L[x,y,z]/(x,y,z)^2,
 \qquad
 \Gamma_L=LQ_3.
\end{equation}
Here $LQ_3$ is the path algebra of $Q_3$ over $L$, and $x,y,z$ also denote their images in $\Lambda_L$.

\begin{theorem}\label{thm:main}
Let $L/k$ be a nontrivial finite separable field extension, and put $d=[L:k]$. Then:
\begin{enumerate}
\item $\Lambda_L$ is a commutative local $k$-algebra of dimension $4d$;
\item $\Gamma_L$ is a $k$-algebra of dimension $5d$;
\item neither algebra is $k$-wild, and each has infinitely many pairwise nonisomorphic generic modules of endolength two.
\end{enumerate}
Consequently, both algebras are counterexamples to the implication from left to right in \eqref{eq:conjecture}, with wildness as in \eqref{eq:wildfunctor}.
\end{theorem}

\begin{corollary}\label{cor:eight}
The real algebra $\C[x,y,z]/(x,y,z)^2$ and, for every prime power $q$, the $\F_q$-algebra $\F_{q^2}[x,y,z]/(x,y,z)^2$ are eight-dimensional counterexamples to Conjecture~2.7 in \cite{Atlas}. Here $\F_q$ denotes the field with $q$ elements.
\end{corollary}

Theorem~\ref{thm:center} proves that a finite-dimensional $k$-algebra whose center contains a nontrivial finite separable extension of $k$ is not $k$-wild. Section~\ref{sec:sourceextension} gives representation embeddings for both algebras with source field $L$.

\section{The obstruction from a separable central field}

In the path algebra of $Q_r$, let $e_i$ be the trivial path at vertex $i$. We use the convention $e_2a=a=ae_1$ for an arrow $a:1\to2$. Thus a left module is a representation $(V_1,V_2;f_1,\ldots,f_r)$ with $f_j:V_1\to V_2$, in the given order of the arrows.

\begin{lemma}\label{lem:encoding}
For every field $k$, there is a fully faithful exact $k$-linear functor
\[
 \modu kQ_2\longrightarrow\modu k\langle u,v\rangle.
\]
\end{lemma}

\begin{proof}
Write $S=kQ_2$, and denote its arrows by $a,b$. The elements $e_1,a,b$ generate $S$ as a unital $k$-algebra, since $e_2=1-e_1$. Let $E_{ij}$ denote the matrix units in $M_3(S)$, with $1_S$ in the indicated entry. Set
\[
 X=E_{12}+E_{23},\qquad
 Y=E_{31}+e_1E_{12}+aE_{13}+bE_{22}.
\]
Let $B$ be the unital $k$-subalgebra generated by $X,Y$. Matrix multiplication gives
\[
 X^2Y=E_{11},\qquad YE_{11}=E_{31}.
\]
For $1\le p,q\le3$, it follows that
\[
 E_{p1}=X^{3-p}E_{31},\qquad
 E_{1q}=E_{11}X^{q-1},\qquad
 E_{pq}=E_{p1}E_{1q}
\]
belong to $B$. Moreover,
\[
 E_{11}YE_{21}=e_1E_{11},\qquad
 E_{11}YE_{31}=aE_{11},\qquad
 E_{12}YE_{21}=bE_{11}.
\]
Since $e_1,a,b$ generate $S$, these identities yield $sE_{11}\in B$ for every $s\in S$. Multiplying by $E_{p1}$ and $E_{1q}$ gives $sE_{pq}\in B$. Hence $B=M_3(S)$, and $u\mapsto X$, $v\mapsto Y$ defines a surjection
\[
 k\langle u,v\rangle\longrightarrow M_3(S).
\]

For a left $S$-module $U$, give $U^3$ its usual matrix action and then restrict along this surjection. A homomorphism between two such modules commutes with every $E_{ij}$, so it is diagonal with three equal component maps $h$. Commuting with every $sE_{11}$ is then exactly the condition that $h$ be $S$-linear. Thus $U\mapsto U^3$ is fully faithful. It is exact and $k$-linear because both properties hold on the underlying vector spaces. Full faithfulness identifies endomorphism rings and their idempotents, so the functor preserves nonzero indecomposables as well.
\end{proof}

\begin{lemma}\label{lem:tensor}
Let $S,A$ be finite-dimensional $k$-algebras and let $F:\modu S\to\modu A$ be an exact $k$-linear functor. Then $T=F(S)$ has a natural $A$--$S$-bimodule structure, is projective as a right $S$-module, and there is a natural isomorphism
\[
 T\otimes_S N\xrightarrow{\ \sim\ }F(N)
 \qquad(N\in\modu S).
\]
\end{lemma}

\begin{proof}
For $s\in S$, let $r_s:S\to S$ be right multiplication by $s$, and define $ts=F(r_s)(t)$ for $t\in T$. Functoriality gives a right $S$-action. Each $F(r_s)$ is $A$-linear, and $k$-linearity identifies the left and right $k$-actions. This defines the required bimodule.

For $n\in N$, let $\lambda_n:S\to N$ send $s$ to $sn$. The formula
\[
 \theta_N(t\otimes n)=F(\lambda_n)(t)
\]
is $k$-bilinear by the $k$-linearity of $F$, and balanced because $\lambda_{sn}=\lambda_n r_s$. It defines a natural $A$-linear map $\theta_N:T\otimes_S N\to F(N)$. This map is an isomorphism for $N=S$ and therefore for every finite free module. Every finite-dimensional $S$-module has a presentation by finite free modules. Applying the two right exact functors to such a presentation shows that $\theta_N$ is an isomorphism for every $N$. Naturality also identifies $F(h)$ with $1_T\otimes h$ for every $S$-linear map $h$.

To prove projectivity, let $D_k=\Hom_k(-,k)$ on finite-dimensional vector spaces. The left $S$-action on $D_kT$ is $(s\varphi)(t)=\varphi(ts)$. The tensor--Hom identification gives
\[
 D_k(T\otimes_S N)\cong\Hom_S(N,D_kT).
\]
The functor on the right is exact on finite-dimensional left $S$-modules, since $F$ and $D_k$ are exact. Choose a surjective right $S$-map $\pi:S^r\to T$. Its dual is an injection $D_kT\to D_k(S^r)$. Exactness of $\Hom_S(-,D_kT)$ provides a retraction of this injection. Dualizing that retraction gives a right $S$-linear section of $\pi$. Thus $T_S$ is projective.
\end{proof}

\begin{lemma}\label{lem:separability}
Let $L/k$ be finite separable, let $S$ be a $k$-algebra, and put $R=L\otimes_k S$. A right $R$-module which is projective as a right $S$-module is projective as a right $R$-module.
\end{lemma}

\begin{proof}
Choose a primitive element $\alpha$ for $L/k$, with minimal polynomial $f\in k[t]$. Under
\[
 L\otimes_k L\cong L[t]/(f(t)),
 \qquad \lambda\otimes p(\alpha)\longmapsto\lambda p(t),
\]
where $p\in k[t]$, write $f(t)=(t-\alpha)g(t)$. Separability gives $g(\alpha)=f'(\alpha)\ne0$. The class
\[
 \varepsilon=\frac{g(t)}{g(\alpha)}\pmod{f(t)}
\]
satisfies $(t-\alpha)\varepsilon=0$ and has value $1$ at $t=\alpha$. Writing $\varepsilon=\sum_j a_j\otimes b_j$ in the tensor product, these identities give
\begin{equation}\label{eq:sepelement}
 \sum_j a_jb_j=1,\qquad
 \sum_j\lambda a_j\otimes b_j
 =\sum_j a_j\otimes b_j\lambda
 \quad(\lambda\in L).
\end{equation}
The second identity first holds for $\lambda=\alpha$ and then for every element of $k[\alpha]=L$.

Let $T$ be the right $R$-module in the statement and let $p:P\to T$ be a surjective right $R$-map. Right $S$-projectivity gives an $S$-linear section $\sigma:T\to P$. Define
\[
 \widetilde\sigma(t)=\sum_j\sigma(ta_j)b_j.
\]
The $L$- and $S$-actions commute, so $\widetilde\sigma$ is $S$-linear. For fixed $t$, applying the $k$-linear map $L\otimes_kL\to P$, $a\otimes b\mapsto\sigma(ta)b$, to \eqref{eq:sepelement} proves
\[
 \widetilde\sigma(t\lambda)=\widetilde\sigma(t)\lambda.
\]
Thus $\widetilde\sigma$ is $R$-linear, and
\[
 p\widetilde\sigma(t)=\sum_jta_jb_j=t.
\]
Every such epimorphism splits, proving the assertion.
\end{proof}

\begin{theorem}\label{thm:center}
Let $L/k$ be a finite separable extension of degree greater than one, and let $A$ be a finite-dimensional $k$-algebra with a unital $k$-algebra embedding $L\hookrightarrow Z(A)$. There is no exact $k$-linear functor
\[
 F:\modu kQ_2\longrightarrow\modu A
\]
which sends every nonzero indecomposable module to a nonzero indecomposable module. In particular, $A$ is not $k$-wild.
\end{theorem}

\begin{proof}
Suppose that $F$ exists, and put $S=kQ_2$ and $T=F(S)$. Lemma~\ref{lem:tensor} identifies $F$ with $T\otimes_S-$ and makes $T$ projective on the right over $S$. The central $L$-action on $T$ commutes with its right $S$-action. Therefore
\[
 t\cdot(\lambda\otimes s)=\lambda(ts)
\]
makes $T$ a right module over $R=L\otimes_kS=LQ_2$. By Lemma~\ref{lem:separability}, it is projective over $R$.

Let $J$ be the ideal in $R$ spanned by the two arrows. Then $J^2=0$ and $R/J\cong L\times L$. Put
\[
 m_i=\dim_L (T/TJ)e_i\qquad(i=1,2).
\]
Lift an $L$-basis of each $(T/TJ)e_i$ to elements of $Te_i$. These lifts define a right $R$-map
\[
 P=(e_1R)^{m_1}\oplus(e_2R)^{m_2}\longrightarrow T
\]
which is an isomorphism after quotienting by $J$. Its cokernel $C$ satisfies $C=CJ$, so $C=CJ^2=0$. The map is surjective and splits because $T_R$ is projective. If $K$ is its kernel, then $P\cong T\oplus K$. Reducing this decomposition modulo $J$ gives $K/KJ=0$, and again $J^2=0$ implies $K=0$. We have proved
\begin{equation}\label{eq:projectives}
 T_R\cong(e_1R)^{m_1}\oplus(e_2R)^{m_2}.
\end{equation}

Choose a primitive element $\alpha$ of $L/k$. Consider the left $S$-module
\[
 N=(L,L;1,m_\alpha),
\]
where $m_\alpha$ is multiplication by $\alpha$ and both copies of $L$ are viewed as $k$-vector spaces. An endomorphism of $N$ is a pair of $k$-linear maps. The first arrow makes them equal, and the second makes their common value commute with multiplication by $\alpha$. Since $k[\alpha]=L$, this common map is $L$-linear and hence is multiplication by an element of $L$. Thus
\begin{equation}\label{eq:testend}
 \End_S(N)=L.
\end{equation}
In particular $N$ is nonzero and indecomposable.

There are two commuting $L$-actions on $F(N)\cong T\otimes_SN$: one comes from $L\subset Z(A)$, and the other from \eqref{eq:testend} through $F$. Both actions are by $A$-endomorphisms. They give a homomorphism
\begin{equation}\label{eq:jointaction}
 L\otimes_kL\longrightarrow\End_A(F(N)),\qquad
 (\lambda\otimes\beta)(t\otimes n)=(\lambda t)\otimes(\beta n).
\end{equation}
To compute this action, tensor \eqref{eq:projectives} with $N$. For each $i$ there is an isomorphism
\[
 e_iR\otimes_SN\xrightarrow{\ \sim\ }L\otimes_ke_iN,
 \qquad
 (\lambda\otimes e_is)\otimes n\longmapsto\lambda\otimes e_isn.
\]
Its inverse sends $\lambda\otimes n_i$ to $(\lambda\otimes e_i)\otimes n_i$. These maps preserve both $L$-actions. Each $e_iN$ is $L$ with its regular action under \eqref{eq:testend}. The $R$-linearity of \eqref{eq:projectives} preserves the first $L$-action, and tensoring that isomorphism with $1_N$ preserves the second. Consequently
\begin{equation}\label{eq:regularaction}
 F(N)\cong(L\otimes_kL)^{m_1+m_2}
 \quad\text{as }L\otimes_kL\text{-modules}.
\end{equation}
Here $m_1+m_2>0$: otherwise $T=0$ and the tensor realization would give $F(N)=0$. Hence \eqref{eq:jointaction} is injective.

Let $f$ be the minimal polynomial of $\alpha$ and write $f(t)=(t-\alpha)g(t)$ as in Lemma~\ref{lem:separability}. Since $g(\alpha)\ne0$ and $\deg g=[L:k]-1>0$, the Chinese remainder theorem gives
\[
 L\otimes_kL\cong L[t]/(f(t))
 \cong L\times L[t]/(g(t)).
\]
Both factors are nonzero. The element $(1,0)$ is therefore an idempotent different from $0$ and $1$. Injectivity of \eqref{eq:jointaction} makes it a nontrivial idempotent $e\in\End_A(F(N))$. Thus
\[
 F(N)=eF(N)\oplus(1-e)F(N)
\]
is a nontrivial decomposition, contrary to the defining property of $F$.

Finally, a representation embedding \eqref{eq:wildfunctor}, composed with the fully faithful exact functor in Lemma~\ref{lem:encoding}, would give the functor just excluded. Hence $A$ is not $k$-wild.
\end{proof}

\section{The commutative local counterexamples}\label{sec:local}

For this section, let $L/k$ be any finite field extension, let $t$ be an indeterminate over $L$, and put $K=L(t)$. The classes of $1,x,y,z$ form an $L$-basis of $\Lambda_L$. The ideal
\[
 \mathfrak m=Lx\oplus Ly\oplus Lz
\]
has square zero and $\Lambda_L/\mathfrak m\cong L$. If $\lambda\in L^\times$ and $r\in\mathfrak m$, then
\[
 (\lambda+r)^{-1}=\lambda^{-1}-\lambda^{-2}r.
\]
Every element of $\mathfrak m$ is square-zero and hence is a nonunit. Thus $\Lambda_L$ is local with Jacobson radical $\mathfrak m$ and $k$-dimension $4[L:k]$.

For every integer $m\ge2$, define a $\Lambda_L$-module $G_m=K\oplus K$ by diagonal scalar action of $L$ and
\begin{equation}\label{eq:localmodule}
 x(v,w)=(0,v),\qquad
 y(v,w)=(0,tv),\qquad
 z(v,w)=(0,t^mv).
\end{equation}
All three operators have image in $W=0\oplus K$ and annihilate $W$. Their pairwise products are therefore zero, so \eqref{eq:localmodule} respects the defining relations of $\Lambda_L$.

For $h\in K$, write $m_h:K\to K$ for multiplication by $h$.

\begin{proposition}\label{prop:localhom}
For $m,n\ge2$,
\begin{equation}\label{eq:localhom}
 \Hom_{\Lambda_L}(G_m,G_n)=
 \left\{
 \begin{pmatrix}m_h&0\\c&m_h\end{pmatrix}:
 h\in K,\ c\in\End_L(K),\ h(t^m-t^n)=0
 \right\}.
\end{equation}
Each $G_m$ is generic, $\el_{\Lambda_L}(G_m)=2$, and the modules $G_m$ are pairwise nonisomorphic.
\end{proposition}

\begin{proof}
A $\Lambda_L$-linear map is $L$-linear, so write it as
\[
 f=\begin{pmatrix}a&b\\c&d\end{pmatrix},
 \qquad a,b,c,d\in\End_L(K).
\]
The equation for $x$ is
\[
 \begin{pmatrix}b&0\\d&0\end{pmatrix}
 =\begin{pmatrix}0&0\\a&b\end{pmatrix},
\]
and hence $b=0$ and $d=a$. The equation for $y$ says $am_t=m_ta$. Because $a$ is $L$-linear, it commutes with multiplication by every polynomial in $L[t]$. Every nonzero polynomial acts invertibly on $K$, so $a$ also commutes with the inverse of each such multiplication. It therefore commutes with multiplication by every element of $K$. For $h=a(1)$ and $s\in K$, this gives
\[
 a(s)=a(m_s(1))=m_s(a(1))=sh.
\]
Thus $a=m_h$. The equation for $z$ becomes $h t^m=t^n h$. There is no further equation on $c$. Conversely, the three generator equations hold for every map in the right side of \eqref{eq:localhom}, which proves the equality.

Fix $m$ and let $E=\End_{\Lambda_L}(G_m)$. Denote an element of $E$ by
\[
 f(h,c)=\begin{pmatrix}m_h&0\\c&m_h\end{pmatrix}.
\]
Composition gives
\[
 f(h,c)f(h',c')=f(hh',\,c m_{h'}+m_hc').
\]
Consequently $f(h,c)\mapsto h$ is a surjective ring homomorphism $E\to K$, with square-zero kernel
\[
 J_E=\{f(0,c):c\in\End_L(K)\}.
\]
For $h\ne0$, the inverse of $f(h,c)$ in $E$ is
\begin{equation}\label{eq:inverse}
 f(h,c)^{-1}
 =\begin{pmatrix}
 m_{h^{-1}}&0\\
 -m_{h^{-1}}c\,m_{h^{-1}}&m_{h^{-1}}
 \end{pmatrix}.
\end{equation}
For $h=0$, the endomorphism has square zero and is not invertible. Hence the nonunits of $E$ are exactly the ideal $J_E$, so $E$ is local with Jacobson radical $J_E$, and $E/J_E\cong K$. In particular $E$ has no nontrivial idempotent, and $G_m$ is indecomposable.

The subspace $W=0\oplus K$ is invariant under every endomorphism in $E$. On both $W$ and $G_m/W$, the action of $f(h,c)$ is multiplication by $h$. Every $h\in K$ occurs. Each of these two modules is therefore a one-dimensional vector space over the field $E/J_E\cong K$ and is simple as an $E$-module. It follows that
\begin{equation}\label{eq:compositionseries}
 0\subset W\subset G_m
\end{equation}
is an $E$-composition series, and $\el_{\Lambda_L}(G_m)=2$.

The module $G_m$ has infinite ordinary length. Indeed,
\[
 0\subset 0\oplus L\subset 0\oplus(L+Lt)
 \subset 0\oplus(L+Lt+Lt^2)\subset\cdots
\]
is a strictly increasing chain of $\Lambda_L$-submodules: the radical acts as zero on the second summand, and the powers of $t$ are $L$-linearly independent. Thus $G_m$ is generic.

If $m\ne n$, the polynomial $t^m-t^n$ is nonzero in every characteristic, so \eqref{eq:localhom} forces $h=0$. Such a map annihilates $W\ne0$ and cannot be an isomorphism. This proves the pairwise nonisomorphism.
\end{proof}

\section{The Kronecker family}\label{sec:kronecker}

Let $L/k$ be a finite extension and let $K=L(t)$, where $t$ is an indeterminate over $L$. Denote the three arrows of $Q_3$ by $a,b,c$. The elements $e_1,e_2,a,b,c$ form an $L$-basis of $\Gamma_L=LQ_3$, since there are no paths of length two. Thus $\dim_k\Gamma_L=5[L:k]$.

For every integer $m\ge2$, define
\[
 H_m=(K,K;1,m_t,m_{t^m}).
\]

\begin{proposition}\label{prop:kronecker}
The modules $H_m$ are pairwise nonisomorphic generic $\Gamma_L$-modules of endolength two. More precisely,
\[
 \End_{\Gamma_L}(H_m)=K,
 \qquad
 \Hom_{\Gamma_L}(H_m,H_n)=0\quad(m\ne n).
\]
\end{proposition}

\begin{proof}
A homomorphism $H_m\to H_n$ consists of two $L$-linear component maps. The $a$-equation makes them equal to a single map $f$. The $b$-equation makes $f$ commute with multiplication by $t$. As in the proof of Proposition~\ref{prop:localhom}, it then commutes with every element of $K$, so $f=m_h$ for some $h\in K$. The $c$-equation is $h(t^m-t^n)=0$. This proves the displayed endomorphism and homomorphism formulas.

The endomorphism ring is a field, so $H_m$ is indecomposable. Its total space is $K\oplus K$ with the diagonal evaluation action of this endomorphism field, giving endolength two. The subrepresentations supported at vertex $2$ with spaces $L+Lt+\cdots+Lt^r$, for $r\ge0$, form a strictly increasing chain. Thus its ordinary length is infinite. The vanishing for $m\ne n$ gives pairwise nonisomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:eight}]
The dimensions and locality are established in Sections~\ref{sec:local} and~\ref{sec:kronecker}. Both algebras contain the specified copy of $L$ in their centers. Since $L/k$ is nontrivial finite separable, Theorem~\ref{thm:center} excludes $k$-wildness. Propositions~\ref{prop:localhom} and~\ref{prop:kronecker} provide infinitely many pairwise nonisomorphic generic modules of endolength two, so neither algebra is generically tame. This proves Theorem~\ref{thm:main}. The extensions $\C/\R$ and $\F_{q^2}/\F_q$ are separable of degree two; substituting $d=2$ gives Corollary~\ref{cor:eight}.
\end{proof}

\section{Embeddings with the extended source field}\label{sec:sourceextension}

The same algebras admit representation embeddings when the source field is $L$.

\begin{proposition}\label{prop:extended}
For every finite extension $L/k$, there are faithful exact $k$-linear representation embeddings
\[
 \modu L\langle u,v\rangle\longrightarrow\modu\Lambda_L,
 \qquad
 \modu L\langle u,v\rangle\longrightarrow\modu\Gamma_L.
\]
The second functor is fully faithful.
\end{proposition}

\begin{proof}
A finite-dimensional left $L\langle u,v\rangle$-module is an $L$-vector space $U$ with two endomorphisms $X,Y$. For another such module $U'$, write $X',Y'$ for its two actions. Define $B(U)=U\oplus U$, with $x,y,z$ acting from the first copy to the second by $1_U,X,Y$, respectively, and annihilating the second copy. A source homomorphism $a:U\to U'$ is sent to $\operatorname{diag}(a,a)$. This is an $L$-linear functor and hence a $k$-linear functor. It is faithful, and it is exact because its underlying vector-space functor is $U\mapsto U\oplus U$. Each $B(U)$ is finite-dimensional over $k$ since $[L:k]<\infty$.

The block calculation used in Proposition~\ref{prop:localhom} gives
\begin{equation}\label{eq:extensionhom}
 \Hom_{\Lambda_L}(B(U),B(U'))=
 \left\{
 \begin{pmatrix}a&0\\c&a\end{pmatrix}:
 a,c\in\Hom_L(U,U'),\ aX=X'a,\ aY=Y'a
 \right\}.
\end{equation}
Suppose that $U$ is nonzero and indecomposable. An idempotent in the target endomorphism ring has diagonal block $a$ satisfying $a^2=a$ in $\End_{L\langle u,v\rangle}(U)$. Thus $a=0$ or $a=1$. The lower-left block equation is $ca+ac=c$. If $a=0$, this gives $c=0$; if $a=1$, it gives $2c=c$, again giving $c=0$ in every characteristic. The target endomorphism ring has only the idempotents $0,1$, so $B(U)$ is indecomposable.

If a map in \eqref{eq:extensionhom} is an isomorphism, its inverse has the same block form. The diagonal blocks of the two compositions show that $a$ has a two-sided inverse. Since $a$ intertwines the two source actions, it is an isomorphism of $L\langle u,v\rangle$-modules. Therefore $B$ reflects isomorphism classes.

For $\Gamma_L$, define
\[
 C(U)=(U,U;1_U,X,Y).
\]
For a source morphism $a:U\to U'$, put $C(a)=(a,a)$. Exactness is tested at each vertex, so $C$ is exact. The identity arrow forces the two components of a homomorphism to be equal, and the other two arrows require their common value $a$ to satisfy $aX=X'a$ and $aY=Y'a$. Thus
\[
 \Hom_{\Gamma_L}(C(U),C(U'))
 \cong\Hom_{L\langle u,v\rangle}(U,U').
\]
The functor is fully faithful. Its endomorphism-ring identifications preserve indecomposability, and full faithfulness reflects isomorphism classes. This proves the proposition.
\end{proof}

\appendix
\section{A direct obstruction over the real field}

For $L=\C$ and $k=\R$, the quaternion division algebra gives a direct proof.

\begin{proposition}\label{prop:quaternion}
Let $A$ be a real algebra with a central element $z_0$ satisfying $z_0^2=-1$. There is no faithful $\R$-linear functor
\[
 F:\modu\R\langle u,v\rangle\longrightarrow\Mod A
\]
which preserves nonzero indecomposable modules.
\end{proposition}

\begin{proof}
Let $\HH$ have real basis $1,I,J,IJ$, with
\[
 I^2=J^2=-1,\qquad IJ=-JI.
\]
For $q=a+bI+cJ+dIJ$, put $\overline q=a-bI-cJ-dIJ$. Then
\[
 q\overline q=\overline q q=a^2+b^2+c^2+d^2.
\]
This is positive for $q\ne0$, and $q^{-1}=\overline q/(q\overline q)$, so $\HH$ is a division algebra. Let $N=\HH$ be a left $\R\langle u,v\rangle$-module with $u,v$ acting by left multiplication by $I,J$. Since $I,J$ generate $\HH$, a source submodule is a left ideal of $\HH$. Hence $N$ is simple.

Right multiplication by $I,J$ gives source endomorphisms $r_I,r_J$ with
\[
 r_I^2=r_J^2=-1_N,\qquad r_Ir_J=-r_Jr_I.
\]
Suppose that $F$ exists and put $M=F(N)$. Faithfulness implies $M\ne0$. Let $U=F(r_I)$, $V=F(r_J)$, and let $Z$ be the endomorphism of $M$ given by multiplication by $z_0$. Functoriality and real linearity give
\[
 U^2=V^2=Z^2=-1_M,\qquad UV=-VU.
\]
Centrality of $z_0$ makes $Z$ an $A$-endomorphism commuting with $U,V$. Therefore
\[
 e=\frac{1_M+ZU}{2}
\]
is idempotent, since $(ZU)^2=1_M$. Furthermore,
\[
 VeV^{-1}=\frac{1_M-ZU}{2}=1_M-e.
\]
As $M\ne0$, this identity rules out $e=0$ and $e=1$. The decomposition
\[
 M=eM\oplus(1_M-e)M
\]
is nontrivial, contradicting indecomposability of $M$.
\end{proof}

For $\Lambda_{\C}$ and $\Gamma_{\C}$, the central scalar $i$ satisfies the hypothesis. Proposition~\ref{prop:quaternion}, together with the explicit generic modules above, therefore proves the eight-dimensional and ten-dimensional real counterexamples directly.

\endgroup

\bigskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup

\begin{thebibliography}{99}
\raggedright

\bibitem{BTCB}
R.~Bennett-Tennenhaus and W.~Crawley-Boevey,
$\Sigma$-pure-injective modules for string algebras and linear relations,
\emph{J. Algebra} \textbf{513} (2018), 177--189.
\href{https://doi.org/10.1016/j.jalgebra.2018.07.032}
{doi:10.1016/j.jalgebra.2018.07.032}.

\bibitem{CB91}
W.~Crawley-Boevey,
Tame algebras and generic modules,
\emph{Proc. London Math. Soc.} (3) \textbf{63} (1991), 241--265.
\href{https://doi.org/10.1112/plms/s3-63.2.241}
{doi:10.1112/plms/s3-63.2.241}.

\bibitem{CB92}
W.~Crawley-Boevey,
Modules of finite length over their endomorphism rings,
in \emph{Representations of Algebras and Related Topics},
H.~Tachikawa and S.~Brenner (eds.),
London Math. Soc. Lecture Note Ser. \textbf{168},
Cambridge University Press, Cambridge, 1992, 127--184.
\href{https://doi.org/10.1017/CBO9780511661853.005}
{doi:10.1017/CBO9780511661853.005}.

\bibitem{CB18}
W.~Crawley-Boevey,
Classification of modules for infinite-dimensional string algebras,
\emph{Trans. Amer. Math. Soc.} \textbf{370} (2018), 3289--3313.
\href{https://www.math.uni-bielefeld.de/~wcrawley/string-revised.pdf}
{Author's revised text}.

\bibitem{Drozd}
Yu.~A.~Drozd,
Tame and wild matrix problems,
in \emph{Representation Theory II},
Lecture Notes in Math. \textbf{832},
Springer, Berlin, 1980, 242--258.

\bibitem{HL}
W.~J.~Heinzer and L.~S.~Levy,
Domains of dimension 1 with infinitely many singular maximal ideals,
\emph{Rocky Mountain J. Math.} \textbf{37} (2007), 203--214.
\href{https://doi.org/10.1216/rmjm/1181069326}
{doi:10.1216/rmjm/1181069326}.

\bibitem{Hochster}
M.~Hochster,
Non-openness of loci in Noetherian rings,
\emph{Duke Math. J.} \textbf{40} (1973), 215--219.
\href{https://doi.org/10.1215/S0012-7094-73-04020-9}
{doi:10.1215/S0012-7094-73-04020-9}.

\bibitem{Gabber}
L.~Illusie, Y.~Laszlo and F.~Orgogozo (eds.),
\emph{Travaux de Gabber sur l'uniformisation locale et la
cohomologie \'etale des sch\'emas quasi-excellents},
Ast\'erisque \textbf{363--364} (2014).
Expos\'e~XIX, by Y.~Laszlo.
\href{https://arxiv.org/abs/1207.3648}{arXiv:1207.3648}.

\bibitem{KL1}
L.~Klingler and L.~S.~Levy,
Representation type of commutative Noetherian rings I: Local wildness,
\emph{Pacific J. Math.} \textbf{200} (2001), 345--386.
\href{https://msp.org/pjm/2001/200-2/pjm-v200-n2-p05-p.pdf}
{Publisher's text}.

\bibitem{KL3}
L.~Klingler and L.~S.~Levy,
Representation type of commutative Noetherian rings III:
Global wildness and tameness,
\emph{Mem. Amer. Math. Soc.} \textbf{176} (2005), no.~832, vii+170 pp.
\href{https://doi.org/10.1090/memo/0832}{doi:10.1090/memo/0832}.

\bibitem{Nagata}
M.~Nagata,
On the closedness of singular loci,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.}
\textbf{2} (1959), 5--12.
\href{https://www.numdam.org/article/PMIHES_1959__2__5_0.pdf}
{Publisher's text}.

\bibitem{Ringel}
C.~M.~Ringel,
On generic modules for string algebras,
\emph{Bol. Soc. Mat. Mexicana} (3) \textbf{7} (2001), 85--97.
\href{https://www.math.uni-bielefeld.de/~ringel/opus/generic.pdf}
{Author's text}.

\end{thebibliography}

\begin{thebibliography}{99}

\bibitem{BGRS1985}
R.~Bautista, P.~Gabriel, A.~V.~Roiter and L.~Salmer\'on,
Representation-finite algebras and multiplicative bases,
\emph{Invent. Math.} \textbf{81} (1985), 217--285.
\href{https://doi.org/10.1007/BF01389052}{doi:10.1007/BF01389052}.

\bibitem{CrawleyBoevey1988}
W.~W.~Crawley-Boevey,
On tame algebras and bocses,
\emph{Proc. London Math. Soc.} (3) \textbf{56} (1988), 451--483.
\href{https://doi.org/10.1112/plms/s3-56.3.451}{doi:10.1112/plms/s3-56.3.451}.

\bibitem{DMM2010}
P.~Dowbor, H.~Meltzer and A.~Mr\'oz,
An algorithm for the construction of exceptional modules over tubular
canonical algebras,
\emph{J. Algebra} \textbf{323} (2010), 2710--2734.
\href{https://doi.org/10.1016/j.jalgebra.2009.12.027}{doi:10.1016/j.jalgebra.2009.12.027}.

\bibitem{DMM2014Integral}
P.~Dowbor, H.~Meltzer and A.~Mr\'oz,
Parametrizations for integral slope homogeneous modules over tubular
canonical algebras,
\emph{Algebras Represent. Theory} \textbf{17} (2014), 321--356.
\href{https://doi.org/10.1007/s10468-012-9386-7}{doi:10.1007/s10468-012-9386-7}.

\bibitem{DMM2014}
P.~Dowbor, H.~Meltzer and A.~Mr\'oz,
An algorithm for the construction of parametrizing bimodules for
homogeneous modules over tubular canonical algebras,
\emph{Algebras Represent. Theory} \textbf{17} (2014), 357--405.
\href{https://doi.org/10.1007/s10468-013-9430-2}{doi:10.1007/s10468-013-9430-2}.

\bibitem{Draxler2001}
P.~Dr\"axler,
Normal forms for representations of representation-finite algebras,
\emph{J. Symbolic Comput.} \textbf{32} (2001), 491--497.
\href{https://doi.org/10.1006/jsco.2000.0480}{doi:10.1006/jsco.2000.0480}.

\bibitem{KomodaMeltzer2008}
S.~Komoda and H.~Meltzer,
Indecomposable modules for domestic canonical algebras in arbitrary
characteristic,
\emph{Int. J. Algebra} \textbf{2} (2008), 153--161.

\bibitem{KussinMeltzer2007}
D.~Kussin and H.~Meltzer,
Indecomposable modules for domestic canonical algebras,
\emph{J. Pure Appl. Algebra} \textbf{211} (2007), 471--483.
\href{https://doi.org/10.1016/j.jpaa.2007.02.001}{doi:10.1016/j.jpaa.2007.02.001}.

\bibitem{Meltzer2007}
H.~Meltzer,
Exceptional modules for tubular canonical algebras,
\emph{Algebras Represent. Theory} \textbf{10} (2007), 481--496.
\href{https://doi.org/10.1007/s10468-007-9067-0}{doi:10.1007/s10468-007-9067-0}.

\bibitem{Ringel1984}
C.~M.~Ringel,
\emph{Tame Algebras and Integral Quadratic Forms},
Lecture Notes in Mathematics \textbf{1099}, Springer-Verlag, Berlin, 1984.
\href{https://doi.org/10.1007/BFb0072870}{doi:10.1007/BFb0072870}.

\bibitem{Ringel1990}
C.~M.~Ringel,
The canonical algebras, with an appendix by W.~W.~Crawley-Boevey,
in \emph{Topics in Algebra, Part~1},
Banach Center Publications \textbf{26}, PWN, Warsaw, 1990, 407--432.
\href{https://doi.org/10.4064/-26-1-407-432}{doi:10.4064/-26-1-407-432}.

\bibitem{Ringel1998}
C.~M.~Ringel,
Exceptional modules are tree modules,
\emph{Linear Algebra Appl.} \textbf{275--276} (1998), 471--493.

\bibitem{Ringel2002}
C.~M.~Ringel,
Combinatorial representation theory: History and future,
in \emph{Representations of Algebras}, Vol.~I,
D.~Happel and Y.~B.~Zhang (eds.), Beijing Normal University Press,
Beijing, 2002, 122--144.
\href{https://www.math.uni-bielefeld.de/~ringel/opus/beijing.pdf}{Author's version}.

\bibitem{Skowronski1997}
A.~Skowro\'nski,
Simply connected algebras of polynomial growth,
\emph{Compositio Math.} \textbf{109} (1997), 99--133.
\href{https://doi.org/10.1023/A:1000245728528}{doi:10.1023/A:1000245728528}.

\end{thebibliography}

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{ARS1995}
M.~Auslander, I.~Reiten and S.~O.~Smal\o,
\emph{Representation Theory of Artin Algebras},
Cambridge Studies in Advanced Mathematics~36,
Cambridge University Press, Cambridge, 1995.

\bibitem{BrustleHan2001}
T.~Br\"ustle and Y.~Han,
Tame two-point algebras without loops,
\emph{Comm. Algebra} \textbf{29} (2001), no.~10, 4683--4692.
\href{https://www.math.uni-bielefeld.de/~bruestle/Publications/2ptnoloop.html}{Author's abstract}.

\bibitem{CrawleyBoevey1992}
W.~W.~Crawley-Boevey,
Modules of finite length over their endomorphism rings,
in \emph{Representations of Algebras and Related Topics},
London Mathematical Society Lecture Note Series~168,
Cambridge University Press, Cambridge, 1992, 127--184.
\href{https://doi.org/10.1017/CBO9780511661853.005}{doi:10.1017/CBO9780511661853.005}.

\bibitem{Duarte2013}
D.~Duarte de Oliveira, V.~Futorny, T.~Klimchuk, D.~Kovalenko
and V.~V.~Sergeichuk,
Cycles of linear and semilinear mappings,
\emph{Linear Algebra Appl.} \textbf{438} (2013), 3442--3453.
\href{https://doi.org/10.1016/j.laa.2012.12.023}{doi:10.1016/j.laa.2012.12.023}.

\bibitem{Han2001}
Y. Han,
Strictly wild algebras with radical square zero,
\textit{Arch. Math. (Basel)} \textbf{76} (2001), no.~2, 95--99.
\href{https://doi.org/10.1007/s000130050548}{doi:10.1007/s000130050548}.

\bibitem{Han2002}
Y.~Han,
Wild two-point algebras,
\emph{J. Algebra} \textbf{247} (2002), no.~1, 57--77.
\hfill\break
\href{https://doi.org/10.1006/jabr.2001.8979}{doi:10.1006/jabr.2001.8979}.

\bibitem{Klimchuk2016}
T.~Klimchuk, D.~Kovalenko, T.~Rybalkina and V.~V.~Sergeichuk,
Tame systems of linear and semilinear mappings and representation-tame
biquivers,
\emph{Contemp. Math.} \textbf{658} (2016), 103--114.
\href{https://doi.org/10.1090/conm/658/13126}{doi:10.1090/conm/658/13126}.

\bibitem{Krause2022}
H. Krause,
\textit{Homological Theory of Representations},
Cambridge Studies in Advanced Mathematics~195,
Cambridge University Press, Cambridge, 2022.
\href{https://doi.org/10.1017/9781108979108}{doi:10.1017/9781108979108}.

\bibitem{Perez2016}
E.~P\'erez,
On semigeneric tameness and base field extension,
\emph{Glasgow Math. J.} \textbf{58} (2016), no.~1, 39--53.
\href{https://doi.org/10.1017/S0017089515000051}{doi:10.1017/S0017089515000051}.

\bibitem{Ringel1975}
C.~M.~Ringel,
The representation type of local algebras,
in \emph{Representations of Algebras},
Lecture Notes in Mathematics~488, Springer, Berlin, 1975, 282--305.

\bibitem{Ringel1979}
C.~M.~Ringel,
Infinite dimensional representations of finite dimensional hereditary
algebras,
\emph{Symposia Math.} \textbf{23} (1979), 321--412.

\bibitem{Ringel2002}
C.~M.~Ringel,
Combinatorial representation theory: history and future,
in \emph{Representations of Algebras}, Vol.~I,
D.~Happel and Y.~B.~Zhang (eds.), Beijing Normal University Press,
Beijing, 2002, 122--144.
\href{https://www.math.uni-bielefeld.de/~ringel/opus/beijing.pdf}{Author's version}.

\bibitem{Ringel2011}
C.~M.~Ringel,
\emph{Combinatorics and representations of quivers and species},
Research Proposal KAU, 2011--2013, \S2.3.
\url{https://www.math.uni-bielefeld.de/~ringel/opus/arbeit/sa.pdf}.

\bibitem{Ringel2015}
C.~M.~Ringel,
Generic representations of wild quivers,
\emph{Int. Math. Res. Not. IMRN} (2015), no.~19, 9727--9735.
\href{https://doi.org/10.1093/imrn/rnu224}{doi:10.1093/imrn/rnu224}.

\bibitem{Schroer2023}
J.~Schr\"oer,
\emph{Atlas of finite-dimensional algebras},
version of December 29, 2023, pp.~9, 41--42 and 204--206.
\url{https://www.math.uni-bonn.de/people/schroer/fd-atlas-files/FD_Atlas.pdf}.

\bibitem{Simson2003}
D.~Simson,
On large indecomposable modules, endo-wild representation type and
right pure semisimple rings,
\emph{Algebra Discrete Math.} (2003), no.~2, 93--118.
\href{https://admjournal.luguniv.edu.ua/index.php/adm/article/download/960/489}{Journal version}.

\bibitem{Unger1990}
L.~Unger,
The concealed algebras of the minimal wild, hereditary algebras,
\emph{Bayreuther Math. Schr.} \textbf{31} (1990), 145--154.

\end{thebibliography}

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{AS05}
D.~M. Arnold and D. Simson,
\emph{Endo-wild representation type and generic representations of finite posets},
Pacific J. Math. \textbf{219} (2005), no.~1, 1--26.
\href{https://doi.org/10.2140/pjm.2005.219.1}{doi:10.2140/pjm.2005.219.1}.

\bibitem{BPS12}
R. Bautista, E. P\'erez and L. Salmer\'on,
\emph{On generically tame algebras over perfect fields},
Adv. Math. \textbf{231} (2012), no.~1, 436--481.
\href{https://doi.org/10.1016/j.aim.2012.04.029}{doi:10.1016/j.aim.2012.04.029}.

\bibitem{BPS14}
R. Bautista, E. P\'erez and L. Salmer\'on,
\emph{Generic modules of tame algebras over real closed fields},
J. Algebra \textbf{419} (2014), 223--276.
\href{https://doi.org/10.1016/j.jalgebra.2014.07.020}{doi:10.1016/j.jalgebra.2014.07.020}.

\bibitem{BPS16}
R. Bautista, E. P\'erez and L. Salmer\'on,
\emph{On centrally generically tame algebras over perfect fields},
J. Algebra \textbf{464} (2016), 1--35.
\href{https://doi.org/10.1016/j.jalgebra.2016.06.016}{doi:10.1016/j.jalgebra.2016.06.016}.

\bibitem{BPS25}
R. Bautista, E. P\'erez and L. Salmer\'on,
\emph{A representation embedding for algebras of infinite type},
J. Pure Appl. Algebra \textbf{229} (2025), no.~6, article 107955.
\href{https://doi.org/10.1016/j.jpaa.2025.107955}{doi:10.1016/j.jpaa.2025.107955}.
Preprint: \href{https://arxiv.org/abs/2406.03370v2}{arXiv:2406.03370v2}, June 20, 2024.

\bibitem{CB88}
W. Crawley-Boevey,
\emph{On tame algebras and bocses},
Proc. London Math. Soc. (3) \textbf{56} (1988), no.~3, 451--483.
\href{https://doi.org/10.1112/plms/s3-56.3.451}{doi:10.1112/plms/s3-56.3.451}.

\bibitem{CB91}
W. Crawley-Boevey,
\emph{Tame algebras and generic modules},
Proc. London Math. Soc. (3) \textbf{63} (1991), no.~2, 241--265.
\href{https://doi.org/10.1112/plms/s3-63.2.241}{doi:10.1112/plms/s3-63.2.241}.

\bibitem{CB92}
W. Crawley-Boevey,
\emph{Modules of finite length over their endomorphism rings},
in \emph{Representations of Algebras and Related Topics},
London Math. Soc. Lecture Note Ser. \textbf{168}, Cambridge University Press, 1992, 127--184.
\href{https://doi.org/10.1017/CBO9780511661853.005}{doi:10.1017/CBO9780511661853.005}.
\href{https://www.math.uni-bielefeld.de/~wcrawley/modulesoffinitelengthovertheirendomorphismrings.pdf}{Author's copy}.

\bibitem{Drozd80}
Yu.~A. Drozd,
\emph{Tame and wild matrix problems},
in \emph{Representation Theory II},
Lecture Notes in Math. \textbf{832}, Springer, Berlin, 1980, 242--258.
\href{https://doi.org/10.1007/BFb0088467}{doi:10.1007/BFb0088467}.

\bibitem{Kasjan01}
S. Kasjan,
\emph{Base field extensions and generic modules over finite dimensional algebras},
Arch. Math. \textbf{77} (2001), no.~2, 155--162.
\href{https://doi.org/10.1007/PL00000475}{doi:10.1007/PL00000475}.

\bibitem{Perez16}
E. P\'erez,
\emph{On semigeneric tameness and base field extension},
Glasg. Math. J. \textbf{58} (2016), no.~1, 39--53.
\href{https://doi.org/10.1017/S0017089515000051}{doi:10.1017/S0017089515000051}.

\bibitem{Atlas}
J. Schr\"oer,
\emph{Atlas of Finite-Dimensional Algebras},
version of December 29, 2023.
\href{https://www.math.uni-bonn.de/people/schroer/fd-atlas-files/FD_Atlas.pdf}{Author's online manuscript}.

\bibitem{Simson03}
D. Simson,
\emph{On large indecomposable modules, endo-wild representation type and right pure semisimple rings},
Algebra Discrete Math. (2003), no.~2, 93--118.
\href{https://admjournal.luguniv.edu.ua/index.php/adm/article/download/960/489}{Journal version}.

\bibitem{Simson05}
D. Simson,
\emph{On Corner type Endo-Wild algebras},
J. Pure Appl. Algebra \textbf{202} (2005), nos.~1--3, 118--132.
\href{https://doi.org/10.1016/j.jpaa.2005.01.012}{doi:10.1016/j.jpaa.2005.01.012}.
\end{thebibliography}
\end{document}